\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,top=25mm,bottom=25mm,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\ifdefined\pdfmapfile\pdfmapfile{+lm.map}\fi
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype,booktabs,xcolor,fancyhdr}
\definecolor{sea}{HTML}{006660}
\definecolor{ink}{HTML}{152C3B}
\definecolor{light}{HTML}{EAF4F1}
\usepackage[colorlinks=true,urlcolor=sea,linkcolor=sea,citecolor=sea]{hyperref}
\hypersetup{pdftitle={A deletion argument for counting permutations with extra exclusions},pdfsubject={Green 97. Proposed theorem on rainbow perfect matchings. Research draft G2.2. Substantial use of AI.}}
\newtheorem{lemma}{Lemma}
\newtheorem{prop}[lemma]{Proposition}
\newtheorem*{claim}{Proposed theorem}
\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}
\newcommand{\1}{\mathbf 1}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\KL}{\operatorname{KL}}
\newcommand{\per}{\operatorname{per}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\av}[1]{\langle #1\rangle}
\newcommand{\good}{\mathcal G}
\newcommand{\eps}{\varepsilon}
\newcommand{\fall}[2]{(#1)_{\underline{#2}}}
\newcommand{\fr}{\mathrm F}
\newcommand{\Dt}{\mathop{\rm det}\nolimits'}

\newcommand{\LL}{\mathcal L}
\newcommand{\boxnote}[1]{\par\noindent\begingroup\setlength{\fboxsep}{9pt}\colorbox{light}{\parbox{\dimexpr\linewidth-2\fboxsep\relax}{\color{ink}#1}}\par\endgroup}
\begin{document}
\thispagestyle{plain}
\noindent{\small\sffamily\bfseries\color{sea}GREEN 97 \quad / \quad PROOF PROPOSAL G2.2 \quad / \quad 29 DECEMBER 2026}
\par\vspace{7pt}
{\noindent\LARGE\sffamily\bfseries\color{ink}A deletion argument for counting\\[3pt] permutations with extra exclusions\par}
\vspace{4pt}
\noindent{\small\sffamily Gabriel Arellano, project contact. ChatGPT developed much of the argument. See Section~\ref{status}.\\
No independent human verification or complete Lean proof of this theorem is recorded.}
\par\vspace{5pt}
\noindent How many permutations avoid repeating a colour when each cell carries several colours? We propose a relative asymptotic for a class of such counts, including ordinary $n$-queens. The argument tests a determinantal approximation under deletion of one cell. We compare a weighted deletion process with a uniform solution. An elementary lower bound separates the entropy argument from the permanent estimate. Section~\ref{half} proves separate determinant bounds for rainbow matchings and states their conditional counting consequences.

\section{Statement}
On a full $n\times n$ board, each cell $e$ carries its row and column (the \emph{axes}) and $d\ge1$ distinct \emph{extra labels} from a finite set $\LL$ disjoint from both axis sets. Keep $d$ fixed. A solution is a permutation of the columns, one cell per row, using each extra label at most once. Write $Q_n$ for the number of solutions. We impose two conditions with constants independent of $n$.
\begin{itemize}\setlength{\itemsep}{2pt}
\item \textbf{Linearity.} Two distinct cells have at most one label in common, counting axes. In particular every extra label forms a matching.
\item \textbf{Strict feasibility.} Some doubly stochastic matrix $W$ satisfies
\[
 c/n\le W_e\le C/n,\qquad \sum_{e\ni\ell} W_e\le1-c\quad(\ell\in\LL),\qquad 0<c<1.
\]
\end{itemize}
Identify $e$ with its label set. Write $r_e$ for its incidence vector, $k=d+2$, $b_i=\exp z_i$. Determine the positive weights by
\begin{equation}\label{bal}
 p_e=\exp(r_e^\top z),\quad u=\sum_e p_e r_e,\qquad
 s_i=\begin{cases}0&i\text{ an axis},\\ b_i&i\in\LL,\end{cases}
 \qquad u+s=\1 .
\end{equation}
Put $D=\diag s$, $M=D+\sum_e p_e r_e r_e^\top$, $g=(\1_{\rm rows}-\1_{\rm cols})/\sqrt{2n}$, $\Gamma=\Dt M=\det(M+gg^\top)$ and $S_2=\sum_e p_e^2$.
\begin{claim}
For every such sequence, \eqref{bal} has a solution unique up to adding a constant to all row logs and subtracting it from all column logs. As $n\to\infty$,
\begin{equation}\label{main}
 \boxed{\quad Q_n=(1+o(1))F_n,\qquad
 F_n=\underbrace{\frac{n!}{n^n}\exp\!\left(-dn-\sum_i z_i\right)}_{T_n}
 \sqrt{\frac{2}{\Gamma}}\,\exp\!\left(-\frac{d(d+1)}4 S_2\right).\quad}
\end{equation}
\end{claim}
\noindent The sum in $T_n$ includes all labels. All factors are shift invariant. For ordinary queens $d=2$ and the exponent is $-3S_2/2$. Section~\ref{examples} checks the hypotheses for Green's problem \cite{green}. Section~\ref{eval} gives an explicit evaluation rule. The proposal concerns ordinary queens, counting symmetric copies separately. It supplies neither a limiting numerical prefactor for queens nor an estimate for the toroidal board.
\newpage
\section{Why this correction, and how to test it}\label{road}
\paragraph{Relation to earlier work.}
In graph terminology the model is a proper linear $d$-fold edge colouring of $K_{n,n}$. Solutions are rainbow perfect matchings. Glock, Munh\'a Correia and Sudakov \cite[Section 2]{gms} use this formulation for queens and give an existence lemma under density and degree hypotheses. Their Propositions 2.3--2.4 also use fractional weights to separate axis and diagonal loads. We seek the total count to relative error $o(1)$. For queens, Simkin's $n$th-root limit \cite[Theorem 1.1]{simkin} allows an error of $o(n)$ in the logarithm. Here the target is $o(1)$.

\paragraph{The determinant heuristic.}
The online study \cite{diy} uses belief propagation, a determinant of loops and comparison with unrestricted permutations to treat a zero mode. Its extrapolation for queens is explicitly heuristic. Our precise finite counterpart, derived in Section~\ref{loops}, is
\begin{equation}\label{Hb}
 \log F_n=H_{\rm B}(p,s)+\tfrac12\log(2\pi n/\mathrm e)
 +\tfrac12\log\frac{2}{\Gamma}+\frac{2-\tr[(M-I)^2]}{4}+O(n^{-1}).
\end{equation}
Here $H_{\rm B}$ is the Bethe entropy evaluated at \eqref{bal}. The comparison uses specified finite expressions. It requires neither an identification with the notebook's implementation nor convergence of a series of loops. Section~\ref{twins} gives two colourings distinguished by the determinant alone.

\paragraph{A way to predict the coefficient.}
A label used by just one cell can never exclude another choice. Removing one such label from each cell preserves every solution. Section~\ref{private} shows that the changes in $\log T$ and $\log\Gamma$, measured with the extra labels minus without, are $-S_2/2$ and $-(d+1)S_2$ up to $O(1/n)$. Thus an ansatz with exponent $-\alpha_d S_2$ must have $\alpha_d-\alpha_{d-1}=d/2$ to pass this test. The permanent case has $\alpha_0=0$. This forces $\alpha_d=d(d+1)/4$ within this ansatz, since $S_2\ge1$. 

\paragraph{Proof strategy.} Let $S$ be a remaining board with $m$ rows and columns. Choosing $e$ deletes all its labels and all cells meeting them, leaving $S-e$. Keep isolated surviving labels, whose balanced weight is one. Write $F(S)$ for \eqref{main} at size $m$ (also replacing $n$ by $m$ in $g$) and $N(S)$ for the true count. Double counting a marked member of a solution gives
\[
 mN(S)=\sum_e N(S-e).
\]
Our local calculation yields $\sum_e F(S-e)/(mF(S))=1+O(m^{-2})$ on regular boards. The proof of this cancellation is in Section~\ref{loc}.

\boxnote{\textbf{Where the global argument can fail.} A path drawn proportionally to child predictions can miss a small set of prefixes carrying many real solutions. The simpler draw $p_e/m$ already gives enough solutions to bound the entropy cost of conditioning. This controls the missing mass under the uniform law. The determinant enters our relative estimate.}
\paragraph{Scope.}
The argument requires a full starting board. Residual boards may have holes. Only the local calculation and its endpoint need a spectral gap as input. For the global argument we derive a gap from common columns. Unused labels can be discarded initially, leaving at most $dn^2$. No bound proportional to the residual size is imposed on their number. A saturated family of $n$ extra labels covering the board violates strict feasibility, since its total load is $n$. Toroidal queens therefore lie outside the statement. Sections~\ref{sharp}--\ref{bounds} test the error orders and the hypotheses.
\newpage
\section{Balance and perturbations}\label{balance}
\begin{lemma}\label{start}
At the initial balance one can choose the shift so that $\sqrt n\, b_i$ on the axes and $s_\ell$ on extra labels lie in $[c_0,1/c_0]$ for a fixed $0<c_0<1$. In particular $p_e\asymp 1/n$.
\end{lemma}
\begin{proof}
On a board with $m$ rows define the convex potential
\[
 \Psi(z)=\sum_e p_e+\sum_{\ell\in\LL}(s_\ell-1)-\sum_i z_i .
\]
Its gradient is $u+s-\1$ and its Hessian is $M$ at any trial point. It is constant along $g$. Take $m=n$ and let $t_\ell=1-\sum_{e\ni\ell}W_e$. Up to an additive constant the potential equals
\[
 \sum_e I(W_e,p_e)+\sum_{\ell\in\LL} I(t_\ell,s_\ell),
 \qquad I(x,y)=x\log(x/y)-x+y,\quad I(0,y)=y.
\]
Indeed the reference masses fill every label exactly. At fixed $n$, bounded sublevels force all products and extra weights into compact positive intervals. This bounds all row-plus-column log sums, hence all coordinates on $g^\perp$. The only null direction of the Hessian is $g$, since extras have positive diagonal slack and the board is full. Minimisation gives existence and the stated uniqueness.

At the trial point $b_i=n^{-1/2}$ on the axes, $s_\ell=1$ elsewhere, the cost is $O(n)$ because $I(t,1)\le1-t$ and $\sum(1-t)=dn$. At the minimum $\sum_{\ell\in\LL}s_\ell=\sum_{\ell\in\LL} t_\ell$ on extras, so
\[
 c\sum_\ell |\log s_\ell|\le \sum_\ell t_\ell\log(1/s_\ell)
 \le O(n)+\sum_\ell(1-t_\ell)=O(n).
\]
Also $\sum_e W_e\log(1/(np_e))=O(n)$ by the cell cost and the bounds on $W$. The positive part of $\log(np_e)$ sums to at most $\sum_e np_e=n^2$. Comparability of $W_e$ with $1/n$ now gives $\sum_e|\log(np_e)|=O(n^2)$.

Set $a_i=\log(\sqrt n\,b_i)$ on axes and equalise the two axis means. Averaging $\log(np_e)$ bounds both means, since each extra occurs at most $n$ times. In a single row all extra labels are distinct, so their total log contribution divided by $n$ is bounded below. Jensen gives $0\ge n^{-1}\sum_{e\ {\rm in\ row}}\log(np_e)$ and thus a uniform upper bound for the row coordinate. The column argument is identical. The axis totals, using $s\le1$ and the opposite upper bound, give lower bounds. Finally $1-s_\ell=u_\ell\le C' s_\ell$ by the axis bounds and the size of the matching. This proves the claim.
\end{proof}

\paragraph{Regularity.}
Call $S$ regular if it has a balance with $\sqrt m\,b_i,s_\ell\in[c_0/3,3/c_0]$ on their respective labels and every two distinct rows have at least $\kappa m$ common available columns, where $\kappa=c_0^{2d}/4$. We may shrink $c_0$ once. Thus regular cell weights are comparable to $1/m$ on their support. Constants below may depend on the fixed margins and $d$.

\begin{lemma}\label{gap}
For a regular state $M\ge c_1(I-gg^\top)$ for a fixed $c_1>0$. The same holds at trial weights within these margins, with the same overlap and every axis total $1+o(1)$.
\end{lemma}
\begin{proof}
For a vector with axis parts $v,w$ and extra part $y$, write $A=\sum p_{ij}(v_i+w_j)^2$. For any rows $i,i'$ sum
$(v_i-v_{i'})^2\le2(v_i+w_j)^2+2(v_{i'}+w_j)^2$ over common columns. Using $p_{ij}\gg1/m$ on the support and summing over row pairs gives $\sum_i(v_i-\bar v)^2=O(A)$. The bounds on both axis totals now give $\sum_j(w_j+\bar v)^2=O(A)$ by inserting $-v_i+v_i$ and summing with weights. On $g^\perp$ the two means agree, so this controls both axis norms. The Hessian energy controls $\norm y_2^2$ by the slacks. It then controls $A$ by the squared triangle inequality and bounded extra loads, since each cell contains just $d$ extras.
\end{proof}

\begin{lemma}\label{inverse}
Suppose $K=M+E$, $E=gg^\top$, has a uniform positive lower bound, $p_e=O(1/m)$, $s_i=O(1)$ and the diagonal of $M$ is bounded above and below by positive constants. Then $K^{-1}$ is uniformly bounded in both the induced supremum and $1$ norms. For a residual $f=\nabla\Psi$ with $\norm f_\infty=o(1)$ there is a balancing change $h\perp g$ with $\norm h_\infty=O(\norm f_\infty)$ and $\norm h_1=O(\norm f_1)$.
\end{lemma}
\begin{proof}
Write $K=\Lambda+B$ with $\Lambda=\diag(M_{ii})$. By linearity $B$ has entries $O(1/m)$, bounded absolute row sums and absolute total $O(m)$, since $\sum p=O(m)$. Each row has Euclidean norm $O(m^{-1/2})$. For $\norm x_\infty\le1$, $B\Lambda^{-1}x$ has Euclidean norm $O(\sqrt m)$ by multiplying its $1$ and supremum norm bounds. The identity
\[
 K^{-1}=\Lambda^{-1}-\Lambda^{-1}B\Lambda^{-1}
          +\Lambda^{-1}BK^{-1}B\Lambda^{-1}
\]
and the spectral bound give the supremum estimate, then symmetry gives the other one.

Solve $\nabla\Psi(z+h)+Eh=0$ by subtracting $K^{-1}$ times this left side from $h$. On a small supremum ball the derivative of the map is $O(\norm h_\infty)$ in induced supremum norm, since each cell product changes by a factor $1+O(\norm h_\infty)$ and absolute Hessian row sums are bounded. The map contracts a ball of radius $2\norm{K^{-1}}_{\infty\to\infty}\norm f_\infty$. Projection onto $g$ forces $h\perp g$. Symmetry gives the same Hessian variation bound in $1$-norm, so $\norm h_1\le C\norm f_1+C\norm h_\infty\norm h_1$ and absorption finishes. The Hessian kernel is independent of positive weights, giving uniqueness modulo $g$.
\end{proof}
The same contraction argument starting at an approximate change $h_0=o(1)$ in supremum norm bounds its distance to the root by a constant times its shifted residual. In both norms the constant is independent of the number of labels.
\section{The local cancellation}\label{loc}
This section uses only linearity, balance, $\max p_e=O(1/m)$ and the gap of Lemma~\ref{gap}. For a function of the choice put $\av f=\sum_e p_e f_e$, of mass $m$. Let $\Delta_e$ mean child minus parent, and set
\[
 J=M-I,\quad H=(M+E)^{-1},\quad C=J(H-E)J,\quad
 w_e=(I-H)r_e,\quad v=\tfrac12\1_{\rm axes}.
\]
\begin{prop}\label{local}
Every child has a balance for $m$ large. With an inherited choice of shift and $R$ the surviving labels,
\begin{align}
 z'-z_R&=(w_e)_R+O_\infty(m^{-2}),\qquad \av w=u-v, \label{move}\\
 D_e^*&=\log\frac{F(S-e)}{p_eF(S)}=O(m^{-1}),\qquad
 \av{D^*}=O(m^{-1}).\label{localmean}
\end{align}
Consequently
\begin{equation}\label{Z}
 Z(S)=\frac{\sum_e F(S-e)}{mF(S)}=1+O(m^{-2}),\qquad
 \frac{F(S-e)}{\sum_b F(S-b)}=\frac{p_e}m(1+O(m^{-1})).
\end{equation}
All errors are uniform in the indicated bounds.
\end{prop}
\begin{proof}
\textbf{Inverse identities.}
At balance $J$ has zero diagonal, and $J_{ij}$ for $i\ne j$ is the weight of the unique cell containing both labels, or zero. Hence
\[
 \tr J^2=k(k-1)S_2=O(1),\qquad
 C=H-I+J+E,\qquad HJ=J-C .
\]
The identities follow on $g^\perp$ by inversion and on $g$ by $Jg=-g$. Since each row of $J$ has Euclidean norm $O(m^{-1/2})$, $C$ and $H-I$ have entries $O(m^{-1})$. Both have bounded Frobenius norm by the spectral bound and $\norm J_{\fr}=O(1)$. Now $Mw_e=Jr_e$, $g^\top w_e=0$, $\norm{w_e}_\infty=O(1/m)$ and $\norm{w_e}_1=O(1)$ by Lemma~\ref{inverse}. Since $Mv=u$ and $v\perp g$, $\av w=(I-H)u=u-v$.

\paragraph{Rebalancing.}
At $z_R$ the child gradient is exactly $-(Jr_e)_R$. Indeed each lost cell other than $e$ meets it once. The trial Hessian is $M_{RR}-L$ with $L$ the restricted contributions of lost cells. At most $k$ lost cells meet any surviving label, so $\norm L_{\infty\to\infty}\le k(k-1)\max p_b=O(1/m)$. The new shift projector $E'=g_Rg_R^\top/(1-1/m)$ dominates $E_{RR}$, hence the shifted trial Hessian retains a gap by restriction. Its diagonal is $1+O(1/m)$.

The residual of the shifted equation at $(w_e)_R$ is $O(m^{-2})$ per coordinate. The omitted $k$ columns of $M$ have entries $O(1/m)$ on $R$, the term $L(w_e)_R$ has this residual size, and $E'(w_e)_R=O_\infty(m^{-2})$ by $g^\top w_e=0$. Taylor's nonlinear remainder obeys the same bound. Lemma~\ref{inverse} proves \eqref{move} and gives $\norm{z'-z_R}_1=O(1)$ since $\norm{Jr_e}_1=O(1)$. These statements hold even for the step crossing a regularity threshold.

\paragraph{Two scalar increments.}
For a cell $b$ put $U_b=r_b^\top u$. Define
\[
 B_2=\sum_b p_b^2 U_b,\qquad X=\tr C,\qquad Y=\tr(DC),\qquad
 \lambda=\frac{(k-1)(k-2)}2 .
\]
Here $b\cap e$ denotes the labels shared by two cells. The mass lost by choosing $e$ is $U_e-(k-1)p_e$. Dropping the corresponding terms and the removed coordinates changes $\Psi$ by
$-2+\log p_e+(k-1)p_e$ before rebalancing. The rebalancing changes its value by
\[
 -\tfrac12(Jr_e)^\top w_e+O(m^{-2})
 =-\tfrac12 r_e^\top C r_e+O(m^{-2}).
\]
Indeed the gradient dotted with the increment contributes the negative full product, with deleted terms and approximation errors $O(m^{-2})$ since $(Jr_e)_e$ on the deleted block is $O_\infty(1/m)$ and $\norm{Jr_e}_1=O(1)$. The quadratic term restores half by the child gradient equation. The integrated Hessian variation costs $O(\norm h_\infty^2\norm h_1)=O(m^{-2})$ for $h=z'-z_R$. Finally $w_e=HJr_e$ and $Er_e=0$.

At balance $\Psi_{\min}=(1-d)m-\sum_i z_i$. The change of $\log T-\Psi_{\min}=\log(m!/m^m)-m$ is $2-1/(2m)+O(m^{-2})$. Thus
\[
 \Delta_e\log T-\log p_e=(k-1)p_e-\frac1{2m}-\tfrac12 r_e^\top C r_e+O(m^{-2}).
\]
Using $\av{r_e r_e^\top}=M-D$ and $\tr(CM)=\tr(J^2(I-E))=k(k-1)S_2-1$ gives
\begin{equation}\label{meanT}
 \av{\Delta\log T-\log p}=-\lambda S_2+Y/2+O(m^{-1}).
\end{equation}
For survivors $\Delta_e\log p_b=r_b^\top w_e+O(m^{-2})$. The weight of choices killing $b$ is $U_b-(k-1)p_b$. Including those choices in the linearised change costs $O(p_b^2/m)$ per $b$ after averaging. Since $r_b^\top\av w=U_b-1$,
\begin{equation}\label{meanS}
 \av{\Delta S_2}=\sum_b p_b^2[2(U_b-1)-U_b]+O(m^{-1})
 =B_2-2S_2+O(m^{-1}).
\end{equation}
Individually $\Delta_e S_2=O(1/m)$ since the killed mass is bounded.

\paragraph{The moving null direction.}
Here subscripts $ee$ refer to the $k$ deleted labels. Write $K=M+E$, $Q=(K_{RR})^{-1}$ and $A=J'-J_{RR}$ on $R$, padding by zeros only in full contractions. Since $K_{RR}+A=M'+g_Rg_R^\top$, its eigenvalue on $g_R$ is $1-1/m$ while the child shift uses one. Jacobi's complementary minor identity gives the exact equality
\begin{equation}\label{minor}
 \Delta_e\log\Gamma=\log\det H_{ee}-\log(1-1/m)+\log\det(I+QA).
\end{equation}
All determinants are positive. As $\tr E_{ee}=1/m$, the first two terms sum to $\sum_{i\in e}C_{ii}+O(m^{-2})$.

\paragraph{A dimension-independent remainder.}
The matrix $A$ is symmetric with zero diagonal. Each lost $b\ne e$ leaves $(k-1)(k-2)$ ordered entries $-p_b$ between surviving labels. Every disjoint $b$ contributes $k(k-1)$ entries $p_b(r_b^\top w_e+O(m^{-2}))$. Their supports do not overlap. The mass of lost cells is $O(1)$ and at most $k$ such cells meet any surviving label. Surviving mass is at most $m$, at most one per label. Consequently
\begin{align}
 \max_i\sum_j|A_{ij}|&=O(1/m),\qquad \sum_{ij}|A_{ij}|=O(1),\nonumber\\
 \tr A^2&=2\lambda\!\!\sum_{b\ne e,\ b\cap e\ne\varnothing}p_b^2
 + k(k-1)\!\!\sum_{b:\,b\cap e=\varnothing}(p'_b-p_b)^2 .\label{A2}
\end{align}
The last sum is $O(m^{-2})$ by \eqref{move} and $S_2=O(1)$. The first is $O(1/m)$ by the lost mass bound. In particular $\|A\|_{\fr}^2=O(1/m)$.

The Schur identity $Q=H_{RR}-H_{Re}H_{ee}^{-1}H_{eR}$ gives $Q-H_{RR}=O(m^{-2})$ entrywise. Thus $V=Q-I$ has entries $O(1/m)$. Also $V=-Q(J+E)_{RR}$, so $\norm V_{\fr}\le\norm Q_{\op}\norm{J+E}_{\fr}=O(1)$. Apply Taylor's formula to the eigenvalues of $Q^{1/2}AQ^{1/2}$. The cubic remainder is $O(\norm A_{\op}\norm A_{\fr}^2)=O(m^{-2})$. The linear term can use $H_{RR}$ by the total bound on $A$. In the quadratic term,
\[
 |\tr(VA^2)|\le\max_{ij}|V_{ij}|\sum_{ij}|(A^2)_{ij}|=O(m^{-2}),\qquad
 |\tr(VAVA)|\le\norm V_{\fr}^2\norm A_{\op}^2=O(m^{-2}).
\]
Indeed the absolute total of $A^2$ is at most the maximum absolute row sum of $A$ times its absolute total. We obtain
\begin{equation}\label{detexp}
 \Delta_e\log\Gamma=\sum_{i\in e}C_{ii}+\tr(HA)-\tfrac12\tr A^2+O(m^{-2}).
\end{equation}
Each displayed contribution is $O(1/m)$, using $\tr A=0$ in the middle one. A finite bound with explicit constants appears in Section~\ref{sharp}.

\paragraph{Taking the mean.}
For distinct $i,j$ in $b$, the mass destroying their entry but keeping both labels is $U_b-u_i-u_j-(k-2)p_b$. Choices disjoint from $b$ contribute $U_b-1+O(1/m)$ in units of $p_b$, by \eqref{move} and the bounded mass of omitted choices. The zero padding therefore gives
\[
 \av{A_{ij}}=J_{ij}\big(u_i+u_j-1+O(1/m)\big)\qquad(i\ne j).
\]
Contract with $H$. The cost of the remainder is $O(1/m)$ since $\sum J_{ij}=k(k-1)m$ and off-diagonal entries of $H$ are $O(1/m)$. As $(HJ)_{ii}=-C_{ii}$ the result is $-2(X-Y)+X+O(1/m)$. In \eqref{A2} the mass hitting $b$ apart from itself is $U_b-kp_b$ and $\sum p_b^3=O(1/m)$. Thus
\begin{equation}\label{meanG}
 \av{\Delta\log\Gamma}=(X-Y)-2(X-Y)+X-\lambda B_2+O(m^{-1})
 =Y-\lambda B_2+O(m^{-1}).
\end{equation}
Combining \eqref{meanT}, \eqref{meanS} and \eqref{meanG} cancels all three leading terms,
\[
 (-\lambda S_2+Y/2)-\tfrac12(Y-\lambda B_2)
 -\tfrac{\lambda}{2}(B_2-2S_2)=0 .
\]
This proves \eqref{localmean}. Expand $\exp D_e^*$ and divide the weighted sum by $m$ to obtain \eqref{Z}.
\end{proof}
\clearpage
\section{Redundant labels and the endpoint}\label{private}
Call a label private if it occurs on only one available cell. A state is terminal if every remaining extra label occurs at most once.
\begin{lemma}\label{remove}
Under the local hypotheses of Section~\ref{loc}, suppose each cell has a designated private extra label. Delete just these labels, keeping all cells. For the reduced quantities, marked by a minus subscript, the balance exists and has a gap and $\max p_-=O(1/m)$. Moreover,
\[
 \log(T/T_-)=-S_2/2+O(m^{-1}),\quad
 \log(\Gamma/\Gamma_-) =-(d+1)S_2+O(m^{-1}),\quad
 S_{2,-}=S_2+O(m^{-1}).
\]
Thus $F/F_-=1+O(m^{-1})$ when the reduced coefficient uses $d-1$.
\end{lemma}
\begin{proof}
A designated label has slack $1-p_e$. At the restricted old weights the new products are $q_e=p_e/(1-p_e)$. Hence the trial Hessian dominates the retained principal block of $M$, with the same shift vector on retained coordinates. The residual has supremum $O(1/m)$ and $1$-norm $O(1)$ by summing $q_e-p_e$ through a label or over the board. Lemma~\ref{inverse} gives a change of these same sizes and preserves the gap by the absolute row sum bound on Hessian variation. In particular $p_{-,e}=p_e(1+O(1/m))$. The difference of the original potential and the restricted trial potential is
\[
 \sum_e[p_e-q_e-p_e-\log(1-p_e)]=-S_2/2+O(1/m).
\]
Rebalancing costs $O(1/m)$ by the residual and increment bounds. This gives the first identity because $\log T-\Psi_{\min}$ depends only on $m$.

Let $B$ be the retained principal block of $M$, $a_e$ the reduced incidence vector. The removed block is the identity. Its Schur complement is $B-V$ with $V=\sum p_e^2 a_e a_e^\top$. Here $Vg=0$, $V\succeq0$, $\norm V_{\op}=O(1/m)$ by row sums, $\tr V=(d+1)S_2$ and $\sum|V_{ij}|=O(1)$. The proof of the inverse estimates in Section~\ref{loc} applies to $B$ since it has diagonal one, the same gap and the same off-diagonal bounds. Thus $(B+E)^{-1}-I$ has entries $O(1/m)$ and bounded Frobenius norm. Subtracting $V$ changes the log determinant by $-\tr V+O(1/m)$, using $\tr V^2\le\norm V_{\op}\tr V$. The reduced matrix $M_-$ has the same diagonal as $B$. By linearity,
$\|M_--B\|_{\fr}^2=(k-1)(k-2)\sum_e(p_{-,e}-p_e)^2=O(m^{-2})$. The shifted log determinant differs from $\log\det(B+E)$ by $O(1/m)$ by the same Taylor argument, subtracting the identity in the linear term. This gives the second identity. The stated cancellation uses $\alpha_d-\alpha_{d-1}=d/2$.
\end{proof}

\paragraph{Uniformity through the reductions.}
In one step the retained shifted block has the old lower bound by restriction, since the shift is supported on axes. Adding the nonnegative trial correction preserves it. At the new balance the operator norm of the change is $O(1/m)$ by symmetry and bounded row sums. For all sufficiently large $m$ one may therefore halve the current lower bound and double the entry constant at each reduction. No estimate here refers to the number of isolated labels.

\boxnote{\textbf{A test of the correction.} The coefficient $\alpha_d=d(d+1)/4$ passes a check that depends only on the counting problem. An extra private label per cell changes the representation, but changes neither the legal permutations nor the leading prediction. This test constrains any correction of the indicated form. It cannot certify that this form captures all contributions.}
\clearpage
\subsection*{The permanent estimate and its exact hypotheses}
\begin{prop}\label{terminal}
Uniformly over terminal states satisfying the local hypotheses as $m\to\infty$, $N(S)=(1+o(1))F(S)$.
\end{prop}
\begin{proof}
Apply Lemma~\ref{remove} $d$ times. Drop isolated labels, each with slack one and a unit diagonal block. Since $d$ is fixed, the accumulated relative error is $O(1/m)$. The final matrix $P$ has entries $\beta_i\beta_j$ on available cells (row and column indices are distinct) and zero elsewhere. It is doubly stochastic. For some fixed $C_*$ and $0<\delta\le1/2$, uniformly in the initial terminal state,
\[
 \max P_{ij}\le C_*/m,\quad
 M_0=\begin{pmatrix}I&P\\P^\top&I\end{pmatrix}
 \succeq\delta(I-gg^\top).
\]
Write $B=P-\1\1^\top/m$ and $\rho=1-\delta$. For $x\perp\1$, $Px\perp\1$. Testing the gap on $(Px,-\rho x)$ gives
\[
 0\le \rho\big(\rho^2\|x\|_2^2-\|Px\|_2^2\big).
\]
Subtract the mean of an arbitrary input to get $\|B\|_{\op}\le\rho$. The two constant modes of $M_0+gg^\top$ have eigenvalues $2,1$. On their orthogonal complement the eigenvalues are $1\pm\sigma_i$, using the singular values of $P$ restricted to $\1^\perp$. Thus
\[
 \Gamma_0=2\det(I-B^\top B),\qquad \max|B_{ij}|\le (1+C_*)/m .
\]
These are precisely the entry and operator bounds of Divoux and Wang \cite[Remark 2.1 and Proposition 3.1, pp.~7--8]{dw}, with $N=m$, $A_0=1+C_*$ and fixed $\rho<1$. Their uniform estimate permits zero entries and supports varying with the prefix. It gives
\[
 \per P=(1+o(1))\frac{m!}{m^m}\det(I-B^\top B)^{-1/2}.
\]
Each supported permutation contributes the same $\prod_{i\ {\rm axis}}\beta_i=\exp(\sum_i z_i)$ at the reduced balance, invariant under opposite axis shifts. Divide by this product and undo the reductions. This is the sole use of the external permanent asymptotic.
\end{proof}

\paragraph{Why the norm matters.}
For a nonsymmetric example index $m=4r$ rows and columns by bit pairs with $r$ copies each. Give $P_{(a,b),(c,d)}$ value $2/m$ if $b=c$ and zero otherwise. Then $P^2=\1\1^\top/m$, so $B^2=0$. Yet $P$ takes the column sign $(-1)^c$ to the row sign $(-1)^b$ without loss. Thus $\|B\|_{\op}=1$ and the determinant vanishes. An eigenvalue test on $B$ would miss the obstruction. We credit McCullagh \cite{mc} for the approximation and use the singular-value version in \cite{dw}.

\paragraph{Where uniformity enters.}
In \cite[Section 3]{dw}, controlling the terms of each fixed degree alone would leave the growing degrees untreated. Proposition~3.8 there controls the generating function near one. Section~3.3, equations (10)--(13), combines this with tail bounds for the auxiliary Gamma variable. The constants can be fixed after $C_*,\delta$ are chosen. Equivalently, if the relative error failed to tend to zero uniformly, one could select a violating sequence of terminal states and apply their result to the corresponding sequence of matrices. This argument provides no finite cutoff for a desired accuracy.
\clearpage
\subsection*{Two exact tests of the permanent step}
For the axis problem on a bipartite support of size $m$ per side, with every vertex of degree $s$, take $P$ equal to $1/s$ on the support. Write $D_0=\det(I-B^\top B)$. If $N$ counts its perfect matchings and $D_0>0$, the ratio in question is
\[
 R=\frac{N}{F_{d=0}}=\frac{N}{m!}\left(\frac{m}{s}\right)^m\sqrt{D_0}.
\]
This follows directly from $\per P=N/s^m$. Both examples below have uniform positive weights on their supports. Both have holes for $r\ge2$.

\paragraph{A fixed gap.}
For $m=3r$ forbid the three diagonal $r\times r$ blocks. Then $s=2r$. On block constants $P$ has eigenvalues $1,-1/2,-1/2$ and it kills the within-block contrasts. Thus $\sqrt{D_0}=3/4$. Each supported permutation sends $j$ rows per block along a three-cycle and $r-j$ in reverse, since the incoming and outgoing totals agree. Assigning rows to blocks and then to columns gives
\[
 N=(r!)^3\sum_{j=0}^r\binom rj^3,\qquad
 R=\frac34\left(\frac32\right)^{3r}\frac{N}{(3r)!}.
\]
Proposition~\ref{terminal} predicts $R\to1$ here.

\paragraph{A closing gap on a connected support.}
For $m=2r$ allow the two full diagonal blocks and just the identity in each off-diagonal block. The graph is connected, $s=r+1$ and $\max P<2/m$. A permutation uses an equal number $j$ of bridges in each direction. Select those rows, then permute freely within each remaining block. Hence
\[
 N=\sum_{j=0}^r\binom rj^2((r-j)!)^2=(r!)^2\sum_{j=0}^r\frac1{(j!)^2}.
\]
The block contrast has eigenvalue $(r-1)/(r+1)$ and the two spaces of symmetric and antisymmetric within-block contrasts have eigenvalues $\pm1/(r+1)$, each with multiplicity $r-1$. Consequently
\[
 \sqrt{D_0}=\frac{2\sqrt r}{r+1}\left(1-\frac1{(r+1)^2}\right)^{r-1},
 \qquad R\ \longrightarrow\ 2\sqrt\pi\,\mathrm e^{-2}\sum_{j=0}^\infty\frac1{(j!)^2}>1 .
\]
Use $\binom{2r}{r}\sim4^r/\sqrt{\pi r}$ and $(r/(r+1))^{2r}\to\mathrm e^{-2}$. The first three summands already give $(9/2)\sqrt\pi>\mathrm e^2$ before multiplication by $\mathrm e^{-2}$. Thus connectivity and the entry bound alone cannot replace the spectral hypothesis in the endpoint estimate. This family lies outside the regularity used in the proof.

\begin{center}\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
Ratio $R$ & $r=10$ & $r=30$ & $r=100$ & $r=1000$\\
\midrule
Three forbidden blocks & 0.988772 & 0.996283 & 0.998888 & 0.999889\\
Two blocks with bridges & 1.026133 & 1.065347 & 1.084407 & 1.092680\\
\bottomrule
\end{tabular}
\end{center}
\noindent The table evaluates the formulas. The companion check \texttt{endpoint.py} also counts small cases by subsets and computes both determinants directly with rational arithmetic.
\clearpage
\section{Two laws on partial solutions}\label{paths}
Write $\gamma=1/(d+1)$ and $L=\lfloor n^{\gamma/4}\rfloor$. Stop at $L$ remaining rows. A prefix is an ordered sequence of $n-L$ mutually compatible cells. Let $\good$ consist of prefixes whose states $S_m$ are all regular and whose last state is terminal. Use the auxiliary law $A$ which draws the next cell proportionally to $F(S_m-e)$ and stops with failure if the child is irregular. The denominator includes \emph{all} children of the regular parent. In particular there is no renormalisation after excluding a bad child.

\paragraph{A finite identity.}
For a good prefix $\omega$, put $R_\omega=N(S_L)/F(S_L)$ and $P_\omega=\prod_{m=L+1}^n Z(S_m)$. Multiplying its successive transition probabilities telescopes to
\[
 \Prb_A(\omega)=\frac{L!}{n!}\frac{F(S_L)}{F_n P_\omega}.
\]
Each completion gives $L!$ full orderings with this prefix. Thus the raw mass of the good prefixes is
\[
 W_{\good}=\frac{L!}{n!}\sum_{\omega\in\good}N(S_L(\omega))
 = F_n\sum_{\omega\in\good}\Prb_A(\omega) R_\omega P_\omega .
\]
Summing the raw mass over \emph{all} compatible prefixes gives $Q_n$, even if it is zero. This identity only needs positive predictions along the relevant transitions and the indicated normalisers. It also applies to a different choice of good prefixes.

\paragraph{An error budget.}
Suppose $|R_\omega-1|\le\varepsilon<1$ and $\sum_m |Z(S_m)-1|\le b<1$ on every good prefix. The product satisfies $1-b\le P_\omega\le\exp(b)$ by induction for the lower bound and $1+t\le\exp t$ for the upper. Hence
\[
 (1-\varepsilon)(1-b)\Prb_A(\good)\ \le\ W_{\good}/F_n\
 \le\ (1+\varepsilon)\exp(b)\Prb_A(\good).
\]
Here Proposition~\ref{terminal} gives $\varepsilon=o(1)$ and \eqref{Z} gives $b=O(1/L)$ since $\sum_{m>L}m^{-2}\le1/L$. Consequently
\begin{equation}\label{transfer}
 \frac{L!}{n!}\sum_{\omega\in\good}N(S_L(\omega))
 =F_n\Prb_A(\good)(1+o(1)).
\end{equation}
We will prove $\Prb_A(\good)\to1$. For $Q_n>0$, ordering a uniform solution at random defines a law $U$ with $W_{\good}=Q_n\Prb_U(\good)$. To conclude we also need $\Prb_U(\good)\to1$. Section~\ref{lower} establishes positivity and the lower bound for studying $U$ separately from \eqref{transfer}.

\boxnote{\textbf{Why both adjustments matter.} Consider the parity colouring in Section~\ref{examples} at $n=6$, stop at $L=2$ and deliberately take the crude predictor $F(S_m)=m!$. Declare success when all four last cells are available and have distinct colours. Then $R_\omega=1$ there and $Z(S_m)$ is the fraction of cells available. Direct enumeration gives
\[
 \Prb_A(\good)=459/4508,\quad \Prb_U(\good)=6/25,\quad W_{\good}/F_6=3/50.
\]
The product reweights the first number to the third. Dividing the third by the second recovers $180/720=1/4$. The companion \texttt{transfer\_test.py} uses rational arithmetic. This illustration tests the identity alone.}
\clearpage
\subsection{The auxiliary process}
Denote the initial weights by superscript $0$. With $x=m/n$ use reference weights
\begin{equation}\label{ref}
 h_\ell=s_\ell^0+xu_\ell^0,\qquad
 \bar b_\ell=\bar s_\ell=s_\ell^0/h_\ell\quad(\ell\in\LL),\qquad
 \bar b_i=b_i^0/\sqrt x\quad(i\text{ an axis}).
\end{equation}
Thus $c_0\le h_\ell\le1$. Start in the shift from Lemma~\ref{start}, inherit the shifts in \eqref{move} and stop for the estimates at first violation of either the weight margins in this scaling or the common-column threshold, including the step causing exit. Freeze the log error $\xi_i=\log(b_i/\bar b_i)$ of a deleted label at its pre-deletion value. Freeze all processes after stopping.

\paragraph{Weights.} By \eqref{move} and \eqref{Z} the expected log increment before subtracting the reference is $(u_i-v_i)/m+O(m^{-2})$ for a live label. Skipping the death step costs $O(m^{-2})$ because its probability is $u_i/m+O(m^{-2})$ and the formal increment is $O(1/m)$. The reference increases in log by $1/(2m)+O(m^{-2})$ on the axes and $(1-\bar s_i)/m+O(m^{-2})$ elsewhere. Since $s_i-\bar s_i=\theta\xi_i$ with $0\le\theta\le1$ by the mean value theorem, in reveal order
\[
 \xi_{t+1}=(1-\theta_t/m)\xi_t+\eta_{t+1}+O(m^{-2}),
 \qquad \E_t\eta_{t+1}=0,\qquad |\eta_{t+1}|\le C/m .
\]
Use $\theta_t=0$ on axes and frozen coordinates. By Azuma's inequality, unweighted martingale partial sums are all $O(L^{-1/4})$ except with probability $O_B(n^{-B})$ for each fixed $B>0$. The sum of squared bounds is $O(1/L)$, giving a tail of at most $2\exp(-c\sqrt L)$ per sum, and there are polynomially many labels and times. In the iterated recursion the products of later factors belong to $[0,1]$ and are pathwise nondecreasing in the increment index. Summation by parts bounds the weighted sum by twice the maximum unweighted partial sum. This handles the dependence of these factors on future draws. The drift errors sum to $O(1/L)$, so all log errors are $O(L^{-1/4})$.

\paragraph{Overlap.}
Fix any two distinct original rows, even after either dies. In column $j$ their two cells have $2d$ distinct extra labels $D_j$ by linearity. Let $I_j$ indicate survival of column $j$ and these extras. Consider
\[
 B_m=\frac1m\sum_j I_j\prod_{\ell\in D_j}h_\ell^{-1},\qquad B_n=1 .
\]
At most $m$ terms are live. Given $I_j=1$, its conditional loss probability is $(1+\sum_{D_j}u_\ell)/m+O(m^{-2})$, because any two of the labels can be removed together by at most one cell, of probability $O(m^{-2})$. The weight including $1/m$ increases by a factor $1+(1+\sum_{D_j}(1-\bar s_\ell))/m+O(m^{-2})$. Stop also at the first violation of the preceding error bound, with a large fixed constant. The conditional drift is then $O(L^{-1/4}/m+m^{-2})$. A deletion changes at most $1+2d$ indicators, since each extra occurs at most once in each row. The total increment is $O(1/m)$ including rescaling. Azuma and a union bound give
\[
 B_m=1+O(L^{-1/4}\log n)
\]
for all pairs and times before and including the stop, outside an event of probability $O_B(n^{-B})$. When both rows remain they have at least $c_0^{2d}m/2$ common columns. Together with the weight bounds, this rules out a first exit on the stated event.

\paragraph{The last state.}
There are $O(n^3)$ original pairs sharing an extra label, by counting at most $dn$ neighbours per cell. Each pair uses four distinct axes. While all four live their conditional loss probability (at least one lost) is $4/m+O(m^{-2})$ by \eqref{Z} and linearity. The chance of reaching $L$ without exit and retaining all four is at most $\prod_{m=L+1}^n(1-4/m+O(m^{-2}))=O((L/n)^4)$. This iterates conditional upper bounds along prefixes that have not yet exited. It bounds a joint event without conditioning on future regularity. A union bound gives $O(L^4/n)=o(1)$. This proves $\Prb_A(\good)\to1$.
\clearpage
\subsection{An elementary lower bound for the entropy argument}\label{lower}
How much of the counting formula does the analysis of a uniform solution actually need? The following estimate suffices. For some fixed $A_*>0$ and all sufficiently large $n$,
\[
 \log Q_n\ge -\sum_i z_i^0-(d+1)n-A_*n^{1-\gamma}.
\]
It follows from balance, the first-order weight movement and the scalar increment of $T$, without the determinant expansion or a permanent estimate.

\paragraph{A second choice of transition.}
While the parent is regular, let $A_0$ draw $e$ with probability $p_e/m$, with the same stopping rule as $A$. The preceding weight proof needs only \eqref{move} and probabilities $p_e(1+O(1/m))/m$. Indeed $\|w_e\|_\infty=O(1/m)$, so the possible relative perturbation changes the averaged increment by $O(m^{-2})$. The overlap and last-state arguments use the same probabilities to estimate single and double hits. Thus $\Prb_{A_0}(\good)=1-o(1)$ as well. This reasoning requires only the leading estimates, even if the second part of \eqref{Z} is unavailable.

\paragraph{What a good prefix buys.}
On $S_L$ the balanced weights form a doubly stochastic matrix supported on available cells. Every set of rows has at least as many neighbouring columns, by summing their mass. Hall's theorem gives a permutation. Since all extras are now private or isolated it is a completion, and $N(S_L)\ge1$. On this board
\[
 -\sum_{\ell\in\LL(S_L)}\log s_\ell
 \ \le\ (3/c_0)\sum_{\ell\in\LL(S_L)}(1-s_\ell)
 \ =\ (3/c_0)dL .
\]
The axis bounds give $-\sum_{\rm axes}z_i=L\log L+O(L)$. Hence $\log T(S_L)\le L\log L+O(L)$, even when isolated labels are retained.

The individual increment before \eqref{meanT} gives $\log T(S-e)-\log T(S)=\log p_e+O(1/m)$. Multiplying along any $\omega\in\good$ yields
\[
 \Prb_{A_0}(\omega)=\frac{L!}{n!}\frac{T(S_L)}{T_n}
       \exp\big(O(\log n)\big),\qquad
 \frac{(L!/n!)N(S_L)}{\Prb_{A_0}(\omega)}
 \ge T_n\exp\big(-O(L\log L+\log n)\big).
\]
Sum with the prefix probabilities. The good mass is at most $Q_n$, so $Q_n>0$ and the claimed bound follows from Stirling's formula and $L\log L+\log n=o(n^{1-\gamma})$, since $0<\gamma\le1/2$.

\boxnote{\textbf{Logical dependencies.} Let $U$ now order a uniform full solution at random. Sections~\ref{entropy}--\ref{thin} use the lower bound above to prove $\Prb_U(\good)=1-o(1)$. The finer estimate \eqref{transfer} uses the local cancellation and the permanent result. The entropy estimate would survive failure of that last step.}

\paragraph{A possible extension.}
The identity for good prefixes applies in any deletion system where each complete object of size $m$ has exactly $m$ distinguishable choices of a member to remove and each completion of a child lifts uniquely. For a new hypergraph matching problem, one could first test a balance-driven process for a coarse count. The crucial extra task is then to control the exceptional prefixes under an actual uniform solution. A repeated pair of labels can give an absent cell fewer than $k$ distinct owners, changing the entropy calculation below. We have no general extension beyond the stated hypotheses.
\clearpage
\section{Entropy of subfamilies}\label{entropy}
Taking the rows as one vertex class and all remaining labels as the other gives a bipartite hypergraph. Solutions are matchings saturating the row class. Dai, Divoux and Kelly \cite[Theorem 1.2]{ddk} give an entropy upper bound under degree and codegree assumptions. Here all vacancy events concern a \emph{full} solution. Random exposure for counting matchings has a precedent in Luria \cite[proof of Theorem 3.1]{luria}. In our setting we expose vacancy markers as well and keep the entropy loss of every nonempty subfamily. Write $\mu$ for the uniform distribution on all solutions. For a nonempty subfamily $\mathcal H$, let $\nu=\mu(\cdot\mid\mathcal H)$, $q_e=\nu(e\text{ chosen})$, $v_\ell=\nu(\ell\text{ vacant})$ for extra labels, and $\tau=-\log\mu(\mathcal H)$. Define
\[
 D_q=\sum_e I(q_e,p_e^0),\qquad D_s=\sum_{\ell\in\LL}I(v_\ell,s_\ell^0).
\]
The cost $\tau$ is retained explicitly because we will condition on a single cell, however rare.

\begin{lemma}\label{cost}
Append one marker per vacant extra label to the chosen cells and expose the resulting $a=n+|\LL|-dn$ objects in a uniformly random order. For an object $y$ with positive inclusion probability $w_y$ ($q_e$ or $v_\ell$), let $P_y$ be the law of the history given that $y$ is next, and $R_y$ its law given that all labels of $y$ remain unexposed. With $j$ objects pending put
\[
 \Delta_j=\sum_{y:w_y>0}(w_y/a)\KL(P_y\Vert R_y).
\]
Then $D_q+D_s+\sum_{j=1}^a\Delta_j=O(n^{1-\gamma}+\tau)$ uniformly in $\mathcal H$.
\end{lemma}
\begin{proof}
Each label has one owner, either a chosen cell or a vacancy marker. The $k$ labels of an absent cell have distinct owners by linearity. In particular $a\ge k$ when $n\ge2$ since there is an absent cell. Write $A_y$ for the event that the labels of $y$ are still available. A marker is available with probability $j/a$. For a cell $e$ all its owners must be pending, so
\[
 \Prb(A_e)=\frac ja\,[q_e+(1-q_e)t_j],\qquad t_j=\frac{\fall{j-1}{k-1}}{\fall{a-1}{k-1}},
\]
where the underlined powers denote falling factorials. Put $\rho_{yj}=a\Prb(A_y)/j$. Let $N(h)$ be the number of solutions in $\mathcal H$ whose augmented object set contains all objects of an ordered prefix $h$. Set $N(h)=0$ for any repeated object. Each such solution has the same chance to produce $h$, so the next-object probability given $h$ is $N(hy)/(jN(h))$. The marginal probability of $y$ at that step is $w_y/a$. For $r=a-j$ put $D_r=|\mathcal H|\fall{a-1}{r}$. The two conditional prefix laws are
\[
 P_y(h)=\frac{N(hy)}{w_yD_r},\qquad R_y(h)=\frac{\1_{A_y(h)}N(h)}{\rho_{yj}D_r}.
\]
Indeed $\fall{a}{r}\,j/a=\fall{a-1}{r}$. On the support of $P_y$ this gives
\[
 \frac{P_y(h)}{R_y(h)}=\frac{N(hy)}{N(h)}\,\frac{\rho_{yj}}{w_y}.
\]
Only $P_y\ll R_y$ is needed. The reverse can fail. For example, on a three-by-three board with one private label per cell, observing the vacancy markers at $(0,1)$ and $(0,2)$ forces $(0,0)$ to be chosen. Its label is still available, but its marker cannot come next.

Along any complete history the count ratios multiply to $1/|\mathcal H|$. Take logs and expectations over the random histories and their successive objects. This gives the exact identity, with $h(w)=-w\log w$ and $h(0)=0$,
\begin{equation}\label{chain}
 \log|\mathcal H|+\sum_j\Delta_j
 =\sum_y h(w_y)+\frac1a\sum_{e:q_e>0}q_e\sum_{j=1}^a\log(q_e+(1-q_e)t_j).
\end{equation}
\clearpage
\paragraph{The average over stages.}
Put $b=k-1=d+1\ge2$ so that $\gamma=1/b$. Draw $t$ uniformly from $[0,1]$ and then $j-1$ with binomial law of parameters $a-1,t$. Integrating each binomial probability gives $1/a$. Also $\E(t_j\mid t)=t^b$ by counting ordered $b$-tuples of successes. Concavity of $\log$ now gives, for $0<q\le1$,
\begin{align*}
 \frac1a\sum_{j=1}^a\log(q+(1-q)t_j)
 &\le\int_0^1\log(q+(1-q)t^b)\,dt\\
 &\le -b+q^\gamma\int_0^\infty\log(1+y^{-b})\,dy
 \le -b+C_b q^\gamma ,
\end{align*}
where $C_b=b+\log2+1/(b-1)$. For the second bound subtract $b\log t$, bound the difference by $\log(1+qt^{-b})$ and put $t=q^\gamma y$. The last bound integrates $\log2-b\log y$ below one and $y^{-b}$ above one. The restriction $d\ge1$ matters here.

\paragraph{Paying for a rare family.}
Write $p^*_y=p_e^0$ for a cell and $p^*_y=s_\ell^0$ for a marker. The reference has total mass $a$, since $\sum p_e^0=n$ and $\sum s_\ell^0=|\LL|-dn$. Each observed or reference label load including markers is one. Hence
\[
 \sum_y w_y\log p^*_y=\sum_i z_i^0,\qquad
 \sum_y h(w_y)=-\sum_i z_i^0-D_q-D_s .
\]
Objects with zero marginal require care. The term $I(0,p^*_y)=p^*_y$ remains in the cost. Omitting it would spoil the second equality. Use $\sum_e q_e=n$ in \eqref{chain}. The resulting inequality is
\[
 \log|\mathcal H|+D_q+D_s+\sum_j\Delta_j
 \le -\sum_i z_i^0-bn+C_b\sum_e q_e^{1+\gamma}.
\]

\paragraph{Absorbing the large marginals.}
Fix $C_0$ with $np_e^0\le C_0$ and take $K=C_0\exp(1+2C_b)$. For $nq_e\le K$ the last sum, including $C_b$, costs at most $C_b K^\gamma n^{1-\gamma}$. When $nq_e>K$ we have
\[
 I(q_e,p_e^0)\ge q_e(\log(K/C_0)-1)=2C_b q_e\ge2C_b q_e^{1+\gamma}.
\]
Absorb these terms to obtain a bound independent of any estimate for $Q_n$,
\[
 \log|\mathcal H|+\tfrac12D_q+D_s+\sum_j\Delta_j
 \le -\sum_i z_i^0-bn+C_b K^\gamma n^{1-\gamma}.
\]
Section~\ref{lower} gives $\log|\mathcal H|=\log Q_n-\tau\ge-\sum_i z_i^0-bn-A_*n^{1-\gamma}-\tau$. Substituting yields
\[
 \tfrac12D_q+D_s+\sum_j\Delta_j\le (A_*+C_b K^\gamma)n^{1-\gamma}+\tau .
\]
Each cost is nonnegative. No lower bound on positive marginals enters this estimate.
\end{proof}

\boxnote{\textbf{A separate consequence.} Take the entire family and drop the costs from the upper bound. Together with Section~\ref{lower} this gives
\[
 \log Q_n=-\sum_i z_i^0-(d+1)n+O(n^{1-\gamma}).
\]
This estimate uses neither the determinant expansion nor the permanent asymptotic. The error still grows with $n$, so it cannot yield the relative estimate \eqref{main}.}
\clearpage
\subsection*{From one exposure stage to vacancy concentration}
\begin{lemma}\label{lists}
Consider polynomially many deterministic lists
\[
 Y=n^{-1}\sum_{a'=1}^{O(n)} c_{a'}\prod_{\ell\in D_{a'}}\1_{V_\ell},
 \qquad V_\ell=\{\ell\text{ vacant}\},
\]
with uniformly bounded coefficients, $|D_{a'}|\le2d$, and bounded occurrences of each extra label per list. Write $Y_0$ for the expression with indicators replaced by $s_\ell^0$. For each list there are constants $c_*,C_*>0$ uniform in the list bounds such that
\[
 \mu(|Y-Y_0|\ge t)\le2\exp(-c_*nt^2)\qquad(t\ge C_*n^{-\gamma/2}).
\]
In particular all $|Y-Y_0|\le n^{-\gamma/4}$ simultaneously except with probability $O_B(n^{-B})$ for every fixed $B>0$.
\end{lemma}
\begin{proof}
Work under any $\nu$ of cost $\tau$. Let $B_\nu=D_s+\sum_j\Delta_j$. Take $n$ sufficiently large that $a\ge n\ge12d$. There are at least $a/6$ integers $j$ in $[a/3,2a/3]$, so some such stage has $a\Delta_j\le6(B_\nu-D_s)$. The choice may depend on the conditioning event. For a marker $\ell$ with $v_\ell>0$ test whether the markers of $D$ were already exposed, where $\ell\notin D$, $|D|\le2d-1$. Write $V_D=\bigcap_{i\in D}V_i$. The two test probabilities under $P_\ell$ and $R_\ell$ are respectively
\[
 c_j\nu(V_D\mid V_\ell),\qquad c_j\nu(V_D),\qquad
 c_j=\frac{\fall{a-j}{|D|}}{\fall{a-1}{|D|}}\ge 6^{-(2d-1)} .
\]
Given a solution, the chance that the owner of $\ell$ is pending is $j/a$, whereas its marker comes next with probability $\1_{V_\ell}/a$. The first conditioning preserves the solution law and the second conditions it on $V_\ell$. On $V_D$ the tested markers are distinct from that owner. The earlier positions form a uniform subset among the other $a-1$ objects under either conditioning.

Let $\mathcal I$ be the $r=O(n)$ labels in one list, $\beta=\min_D c_j>0$, and $H$ the largest number of terms containing one label. Put $K=\max|c_{a'}|$. Pinsker bounds the test difference by $\sqrt{\KL(P_\ell\Vert R_\ell)/2}$. Multiply by $v_\ell/c_j$ and sum, taking the worst $D$ per label. Cauchy--Schwarz and $I(x,y)\ge(x-y)^2/2$ on $[0,1]$ give
\[
 \sum_{\ell\in\mathcal I}\sup_D|\nu(V_D\cap V_\ell)-s_\ell^0\nu(V_D)|
 \le \beta^{-1}\sqrt{ra\Delta_j/2}+\sqrt{2rD_s}.
\]
The first term uses $\sum_{\ell\in\mathcal I}v_\ell\le r$. The second covers replacement of $v_\ell$ by $s_\ell^0$, including $v_\ell=0$. Replace one factor at a time. Each label occurs at most $H$ times and the other replaced factors have modulus at most one. For $r\le An$, Cauchy--Schwarz on the two square roots gives
\[
 |\E_\nu Y-Y_0|\le KH\sqrt{A(3\beta^{-2}+2)B_\nu/n}
 \le C\sqrt{n^{-\gamma}+\tau/n}
\]
by Lemma~\ref{cost}. Empty lists or lists of constants have zero error.
Take either one-sided deviation of size at least $t$ as the conditioning event, if nonempty. The left side is then at least $t$. For $t\ge\sqrt2 C n^{-\gamma/2}$ this forces $\tau\ge nt^2/(2C^2)$. The stated tail bound follows by the definition of $\tau$. Take a union bound at $t=n^{-\gamma/4}$ for the last assertion.
\end{proof}

\boxnote{\textbf{Why the occurrence bound matters.} The argument allows a different set $D$ at each label and a different stage for each conditioning event. It still charges a label at most $H$ times in one list. Repeating one uncertain indicator $n$ times would instead leave the indicator itself after division by $n$.}
\clearpage
\section{Thinning a uniform solution}\label{thin}
Conditional on the full solution, the $m$ unrevealed chosen cells under $U$ are a uniform subset. A live axis requires its owner to be retained. A live extra label is either originally vacant or has its chosen cell retained. Conditioning on a live label or two surviving rows thus forces at most two chosen cells. With $b\le2$ forced, the probability of retaining $r=O_d(1)$ further specified owners is
$\fall{m-b}{r}/\fall{n-b}{r}$. Uniformly for $m\ge L$ and large $n$,
\[
 0\le x^r-\frac{\fall{m-b}{r}}{\fall{n-b}{r}}\le
 \frac{x^r}{m}\left(rb+\binom r2\right)=O(1/n).
\]
Each factor lies between $x(1-(b+i)/m)$ and $x$, for $0\le i<r$. Multiply and bound the loss by the sum of the relative losses. For $r=0$ the difference is zero.

\paragraph{Trial balance.}
Use \eqref{ref} on survivors, so the trial product on cell $e$ with extras $D(e)$ is $p_e^0/(x\prod_{\ell\in D(e)}h_\ell)=O(1/m)$. Put $f_\ell=(x+(1-x)\1_{V_\ell})/h_\ell$.
For a live axis $i$ and a live extra $\ell$ respectively, the conditional expectations of their trial cell totals given the full solution and survival of that label are
\begin{align}
 &\sum_{e\ni i} p_e^0\prod_{a\in D(e)}f_a+O(1/m),\label{axes}\\
 &\frac{x}{h_\ell}\sum_{e\ni\ell}p_e^0\prod_{a\in D(e)\setminus\{\ell\}}f_a+O(1/m).\label{extra}
\end{align}
For any absent cell the needed owners are distinct by linearity. One other axis must survive in \eqref{axes}, two axes in \eqref{extra}. The one possible chosen cell contributes $O(1/m)$ in either calculation. Each of at most $n$ retention errors costs $O(1/(nm))$.

Fix these expressions for every label and time \emph{before} sampling the full solution. Upon expansion they are lists from Lemma~\ref{lists}, since $np_e^0=O(1)$, $h_\ell\ge c_0$, and each other extra meets the fixed label in at most one cell. Replacing vacancy indicators by $s^0$ turns each $f$ into one. For typical full solutions the expectations are therefore $1+o(1)$ on axes and $xu_\ell^0/h_\ell+o(1)=1-\bar s_\ell+o(1)$ on extras, simultaneously.

For two rows, count columns for which all $2d$ corresponding extras are originally vacant. Each extra appears in at most two terms. Lemma~\ref{lists} gives at least $(c_0^{2d}-o(1))n$ such columns for every pair. If $M$ columns qualify, the conditional expected number retained is at least $xM-2\ge(c_0^{2d}-o(1))m$. Forced columns are retained, and each other column has retention probability $(m-2)/(n-2)\ge x-2/n$. Each contributes a common column.

\paragraph{Conditional concentration.}
Swapping a sampled and an unsampled unforced owner changes a trial label sum by $O(1/m)$. The label's own owner, when present, is forced, and each other changed label meets it in at most one cell. The normalised count of retained qualifying columns has the same bound. In sequential sampling two possible next choices admit a coupling of continuations by transposition, so the conditional expectation martingale has increments $O(1/m)$. In at most $m$ draws Azuma at tolerance $L^{-1/4}$ gives a tail at most $2\exp(-c m L^{-1/2})$. Multiply by survival probabilities and take the polynomial union bound over labels, pairs and times. The trial gradient has supremum $o(1)$ and the overlap has a strict margin. Lemmas~\ref{gap} and \ref{inverse} give regularity throughout except with probability $O_B(n^{-B})$ for each fixed $B>0$.

\clearpage
\subsection{The obstruction from two owners}\label{cross}
Here a conflict means sharing an extra label. The cells necessarily have different rows and columns. The four axes have four, three or two distinct owners in the full solution. With four, a union bound gives $O(n^3)(L/n)^4$. With three, one chosen cell identifies a row with a column. Choose this cell and its role in the rectangle (a conflicting cell or a crossed corner), then one free coordinate in $O(n)$ ways. The last coordinate has at most $d$ choices, since one conflicting cell is now known and each of its extras occurs at most once in the specified row or column of the other. The total is $O(n^2)(L/n)^3$.

With two owners, the two chosen cells must be the opposite corners to the conflicting pair, since the conflicting cells cannot both be chosen. On the ordinary queens board, two opposite corners on a diagonal force the rectangle to be a square, with its remaining corners on the other diagonal. The two owners would attack each other. Thus \textbf{ordinary queens do not need Lemma~\ref{two}}.

For general labels this case genuinely occurs. With extra label $i+j$ the identity permutation is legal. For any surviving rows of opposite parity, both crossed cells survive as their common odd sum was originally vacant. A random set of $L\to\infty$ rows from this fixed solution contains both parities with probability tending to one. No uniform assertion for every fixed solution can suffice.

\begin{lemma}\label{two}
Under $\mu$ the expected number of ordered pairs of chosen cells whose two crossed cells share an extra label is $O(n^{2-\gamma}/\log n)$.
\end{lemma}
\begin{proof}
For cell $e=(i,j)$ let $B_e$ be the possible opposite cells $f=(i',j')$ with $i'\ne i$, $j'\ne j$ and the crossing property. Fix $i'$. Each of the $d$ extras at $(i',j)$ permits at most one $j'$ in row $i$. Thus $|B_e|\le dn$ and $\sum_{f\in B_e}p_f^0=O(1)$.

Write $q_e=\mu(e\text{ chosen})$ and condition on $e$ for each $q_e>0$. Lemma~\ref{cost} applies with $\tau=\log(1/q_e)$. For any $\theta>0$, minimising $I(x,y)-\theta x$ gives
$I(x,y)\ge\theta x-(\mathrm e^\theta-1)y$.
Hence
\[
 \theta\sum_{f\in B_e}\mu(f\text{ chosen}\mid e\text{ chosen})
 \le D_q(\mu\mid e)+(\mathrm e^\theta-1)\sum_{f\in B_e}p_f^0
 =O\big(n^{1-\gamma}+\log(1/q_e)+\mathrm e^\theta\big).
\]
Here $D_q(\mu\mid e)$ uses the conditional marginals against the \emph{original} balanced weights. Choose $\theta=(1-\gamma)\log n$. Multiply by $q_e$ and sum, using $\sum q_e=n$ and $\sum q_e\log(1/q_e)\le n\log n$ by row entropy. Division by $\theta$ proves the claim without any lower bound on $q_e$.
\end{proof}
Each such pair of owners survives with probability at most $(L/n)^2$. Ignoring additional restrictions only increases the bound. The total probability of a nonterminal last state under $U$ is therefore at most
\begin{equation}\label{last}
 O\!\left(\frac{L^4+L^3}{n}+\frac{L^2n^{-\gamma}}{\log n}\right)=o(1).
\end{equation}
This holds for the stated $L$, or for $L=\lfloor n^\alpha\rfloor$ with $0<\alpha<1/4$ and $\alpha\le\gamma/2$. For ordinary queens the last term can be dropped.

\paragraph{Conclusion of the proposed proof.}
We have $\Prb_U(\good)=1-o(1)$. The left side of \eqref{transfer} equals $Q_n\Prb_U(\good)$. Both good probabilities tend to one, giving \eqref{main}. More precisely, if $\varepsilon(L)$ bounds the uniform relative error in Proposition~\ref{terminal}, the preceding estimates give
\[
 \left|Q_n/F_n-1\right|
 =O\!\left(\varepsilon(L)+L^{-1}+(L^4+L^3)/n+L^2n^{-\gamma}/\log n\right).
\]
Here $L$ is the stated power cutoff and the superpolynomially small exit probabilities have been absorbed. No effective rate for $\varepsilon(L)$ is assumed.\hfill$\square$
\clearpage
\section{Examples and tests}\label{examples}
All coordinates start at zero. In different label families the names are distinct, even for equal numerical values.

\subsection{Ordinary queens and a change of slope}
Use $i+j$ and $i-j$. Linearity follows from unique intersections of nonparallel lines. For strict feasibility we give a rational witness with an integer proof checked in Lean. Set $m=\lfloor n/4\rfloor$ for $n\ge4$. Take the vector $a$ constant on five consecutive bands,
\[
 \begin{array}{c|rrrrr}
  \text{length}&m&m&n-4m&m&m\\
  \hline
  a_i & 1&-1&0&-1&1\\
  \text{band index }t_i &0&1&2&3&4
 \end{array}
 \qquad W_{ij}=\frac{16-a_i a_j}{16n}.
\]
The middle band may be empty. Since $\sum a_i=0$, $W$ is doubly stochastic with entries between $15/(16n)$ and $17/(16n)$. For $0\le h<n$ we have
\[
 \sum_{i<n-h}a_i a_{i+h}\ge 4m-9h.
\]
Indeed $\sum a_i^2=4m$. Dropping the last $h$ terms costs at most $h$. The additional loss per term is at most $2(t_{i+h}-t_i)$, whose sum is at most $8h$ by telescoping. Thus the sum of the numerators on that diagonal is at most $16n-4m-7h\le31n/2$, using $4m\ge n/2$. Symmetry and $a_{n-1-i}=a_i$ cover all differences and sums. Every diagonal load is at most $31/32$. This checks the hypotheses of the proposed theorem, with $c=1/32$.

On an ordinary board a solution is a set of $n$ mutually nonattacking queens, without a symmetry quotient. If instead one draws $n$ labelled squares independently with replacement, the success probability is $n!Q_n/n^{2n}$. Coincidences fail and every legal set admits exactly $n!$ orders. This explains the connection with the project's earlier sampling question.

\paragraph{Other slopes.}
The same witness covers $i+j$ alone, the pair $i+j,2i-j$, or all three slopes, because a $2i-j$ class contains at most $\lceil n/2\rceil$ cells. In the last case the predicted coefficient is $3$. With only $2i-j$, transposition gives the condition that $2p(i)-i$ be distinct for a permutation $p$, as in OEIS A322859. Oakwood \cite{oak} reports an $n$th-root limit for the normalised count. Our proposed estimate uses an $n$-dependent predictor. It does not evaluate that limit.

\subsection{Rainbow perfect matchings}
A proper edge colouring of $K_{n,n}$ is an assignment of one colour per cell, never repeated in a row or column. A perfect matching is rainbow if all its colours differ. Here $d=1$ and linearity follows from properness. If the largest colour class has size at most $(1-\delta)n$ for fixed $\delta>0$, then $W_{ij}=1/n$ suffices. Thus the proposed theorem would give a relative asymptotic for every such sequence of colourings. For this fixed gap Montgomery, Pokrovskiy and Sudakov \cite[Theorem 1.9]{mps} already guarantee $(1-o(1))n$ edge-disjoint rainbow perfect matchings. A packing does not determine the total count. Perarnau and Serra \cite[Theorem 3 in the preprint]{rainbow} also allow nonproper colourings. They obtain general bounds at maximum multiplicity $\le n/12$ and a relative estimate for multiplicity $o(\sqrt n)$. The example below has multiplicity $n/2$.

If every class has size $\rho n$ with $0<\rho\le1-\delta$, then $|\LL|=n/\rho$, $p_e=1/n$, $s=1-\rho$ and $b_{\rm axis}=[n(1-\rho)]^{-1/2}$. Hence the prediction simplifies to
\[
 Q_n\sim n!\left[\mathrm e^{-1}(1-\rho)^{1-1/\rho}\right]^n
       \sqrt{2/\Gamma}\,\mathrm e^{-1/2}.
\]
Only the determinant still sees the incidence pattern.

\clearpage
\paragraph{One explicit test.}
For even $n$ give $(i,j)$ the single colour $(i\bmod 2,(i+j)\bmod n)$. The colouring is proper and each of $2n$ classes has size $n/2$. Let $R,C$ be the row-to-colour and column-to-colour blocks of $M$ and $P=\1\1^\top/n$. The colour block is the identity. Entrywise
\[
 (RR^\top)_{ii'}=(CC^\top)_{ii'}=\1_{\{i\equiv i'\bmod 2\}}/n,
 \qquad RC^\top=P/2.
\]
For instance, a column sees one colour per residue, with its first coordinate determined by the parity of that residue minus the column index. A fixed row shares exactly $n/2$ of these colours. In the Schur complement on axes the constant row and column modes have matrix $\left(\begin{smallmatrix}1/2&1/2\\1/2&1/2\end{smallmatrix}\right)$. Each parity contrast has eigenvalue $1/2$, and the remaining eigenvalues are one. The shift replaces the zero by one. Thus $\Gamma=1/4$ and the proposal gives
\begin{equation}\label{parity}
 Q_n\sim\sqrt{8/\mathrm e}\ n!(2/\mathrm e)^n\qquad(n\text{ even}).
\end{equation}

\begin{center}
\small
\begin{tabular}{@{}rrrr@{}}
\toprule
$n$ & Exact $Q_n$ & $Q_n/F_n$ & $Q_n/F_n$ omitting $\exp(-1/2)$ from $F_n$\\
\midrule
4 & 16 & 1.326078 & 0.804307\\
6 & 180 & 0.918606 & 0.557163\\
8 & 6\,400 & 1.077402 & 0.653477\\
10 & 294\,200 & 1.016545 & 0.616566\\
12 & 20\,798\,208 & 1.005692 & 0.609983\\
14 & 2\,042\,993\,456 & 1.002683 & 0.608158\\
16 & 265\,622\,454\,272 & 1.003412 & 0.608600\\
\bottomrule
\end{tabular}
\end{center}
The script \texttt{parity.py} counts injections separately on even and odd rows, enforcing distinct residues in each group and joining complementary column sets. Direct enumeration agrees through $n=8$. The determinant was also evaluated from the full incidence matrix. The ratios need not improve monotonically in this range.

\paragraph{What changes when the rows are regrouped?}
The following finite identity puts this example and the next on the same footing. Split the rows into any two groups of equal size, encoded by signs $\sigma_i=\pm1$, and colour by $(\sigma_i,(i+j)\bmod n)$. The row calculation is unchanged with groups in place of parity. Still $RC^\top=P/2$. Columns $j$ and $j+h$ share one colour for each $i$ with $\sigma_i=\sigma_{i-h}$, so
\[
 (CC^\top)_{j,j+h}
   =\frac{1}{2n}+\frac{1}{2n^2}\sum_i\sigma_i\sigma_{i-h},
 \qquad
 \widehat\sigma_t=\frac1n\sum_i\sigma_i\exp(-2\pi\mathrm i ti/n).
\]
All indices here are cyclic. Multiplying by the Fourier vector at frequency $t\ne0$ kills the constant term. Setting $i'=i-h$ in the double sum gives the eigenvalue $|\widehat\sigma_t|^2/2$. The constant column eigenvalue is $1/2$ by balance of the signs. The shifted constant modes still contribute one and the row contrast contributes $1/2$. Hence
\[
 \Gamma=\tfrac12\prod_{t=1}^{n-1}\big(1-|\widehat\sigma_t|^2/2\big).
\]
This is an identity for the predictor, independent of the proposed asymptotic. The code compares it with the full shifted determinant for all 1,272 balanced sign vectors at even sizes 4 through 12, including both choices of sign. An independent count for such splits would test the dependence on incidence while holding all label loads fixed.

\newpage
\subsection{Two boards distinguished only by the determinant}\label{twins}
For $4\mid n$ compare the parity colouring above, now called A, with the single colour
\[
  \mathrm B(i,j)=\big(\lfloor i/2\rfloor\bmod 2,\ (i+j)\bmod n\big).
\]
Thus A groups rows by even and odd indices, while B groups residues $\{0,1\}$ and $\{2,3\}$ modulo four. Both are proper. Both have $2n$ classes of size $n/2$, the same constant products, the same vacancy weights, $S_2=1$ and the same Bethe entropy. Dropping the determinant predicts identical counts to relative order $o(1)$.

For B, $RR^\top$ again has entry $1/n$ within row groups and zero between them, and $RC^\top=P/2$. Columns at distance $h$ share as many colours as there are residues $i$ for which $i$ and $i+h$ have the same group. Thus
\[
 (CC^\top)_{jj'}=\frac1n
 \begin{cases}
  1 & j-j'=0\bmod4,\\
  1/2 & j-j'\text{ odd},\\
  0 & j-j'=2\bmod4 .
 \end{cases}
\]
On vectors constant on the four residue classes this is the circulant with first row $(1,1/2,0,1/2)/4$ and eigenvalues $1/2,1/4,0,1/4$. It vanishes on the orthogonal complement. The two constant axis modes contribute one after the shift. The row contrast contributes $1/2$, and the nonconstant column modes contribute $(3/4)^2$. Hence
\[
 \Gamma_{\rm A}=\tfrac14,\quad \Gamma_{\rm B}=\tfrac9{32},\qquad
 \boxed{\quad Q_{\rm A}/Q_{\rm B}\longrightarrow\sqrt{9/8}=1.060660\ldots\quad}
\]
under \eqref{main}. This ratio isolates a constant-order prediction that cannot be tested from the exponential growth rate.
\begin{center}\small
\begin{tabular}{@{}rrrrr@{}}
\toprule
$n$ & Exact $Q_{\rm A}$ & Exact $Q_{\rm B}$ & Ratio & Ratio divided by $\sqrt{9/8}$\\
\midrule
4 & 16 & 12 & 1.333333 & 1.257079\\
8 & 6\,400 & 5\,952 & 1.075269 & 1.013773\\
12 & 20\,798\,208 & 19\,649\,952 & 1.058436 & 0.997903\\
16 & 265\,622\,454\,272 & 250\,745\,405\,440 & 1.059331 & 0.998747\\
\bottomrule
\end{tabular}
\end{center}
For either colouring let $a(Y)$ count assignments of the first row group bijectively to columns $Y$ with distinct sums modulo $n$. The other group is a translate of the first by one or two rows. This shifts all sums by a constant and preserves distinctness. Consequently $Q=\sum_Y a(Y)a(Y^c)$ exactly. The companion \texttt{twins.cpp} computes these integers by a direct search on one group. It agrees with direct enumeration for $n=4,8$ and with the separate decomposition in \texttt{parity.py} for A throughout. Four sizes cannot establish the limit.

\paragraph{Local tests.}
The companion \texttt{local.py} balances each child separately and computes $Z-1$ with and without the quadratic correction in \eqref{main}. It tests 8,623 choices across 20 parent states, including three residual boards. The following entries are for full boards of size 32.
\begin{center}\small
\begin{tabular}{@{}lrr@{}}
\toprule
Extras & Without correction & With correction\\
\midrule
Ordinary queens & $+0.0802583$ & $+0.00780230$\\
Parity colour & $+0.00865667$ & $+0.000413657$\\
$i+j,\ 2i-j$ & $+0.0598356$ & $+0.00301198$\\
$i+j,\ i-j,\ 2i-j$ & $+0.226733$ & $+0.0159957$\\
\bottomrule
\end{tabular}
\end{center}
In these 20 tests the correction always reduced the absolute defect. Two corrected defects were negative. These floating-point diagnostics can expose algebra or implementation errors. They establish neither a uniform rate nor typicality under either law.
\clearpage
\section{A finite comparison with the loop heuristic}\label{loops}
This section is independent of the counting proof. It makes precise which expression that proof would justify. For each label take the entropy of its incident choices with an additional vacancy outcome for extra labels. Subtract $k-1$ copies of the binary entropy at each cell, as in the Bethe construction \cite{bethe}. At \eqref{bal} this gives
\[
 H_{\rm B}=-\sum_e p_e\log p_e-\sum_{\ell\in\LL}s_\ell\log s_\ell
           +(k-1)\sum_e(1-p_e)\log(1-p_e).
\]
The first two sums together equal $-\sum_i z_i$. The last equals $-(k-1)n+(k-1)S_2/2+O(n^{-1})$ since $\sum p_e^3=O(1/n)$. Now $\tr J^2=k(k-1)S_2$. Stirling's formula proves \eqref{Hb}.

\paragraph{Removing one zero mode exactly.}
To specify a finite loop determinant, index rows by incidences $(e,i)$ and put $A_{(e,i),j}=\1_{\{i=j\}}$. Use block diagonal matrices $L,W$ with $L_e=\1\1^\top-I_k$, $W_e=p_e I_k/(1-p_e)$. Define
\[
 \mathcal D(t)=\det[I+tWL(AA^\top-I)].
\]
A step changes label within one cell, then changes cell at that label. This is a finite determinant of the kind associated with nonbacktracking walks \cite{mori}. For $kp_e<1$ throughout, factor near $t=1$ by the matrix determinant lemma,
\begin{align*}
 \mathcal D(t)&=\det(I-tWL)\det K(t),\\
 K(t)&=I+A^\top[(I-tWL)^{-1}-I]A,\qquad
 K(1)=M+V,\qquad
 V=\sum_e\frac{(k-1)p_e^2}{1-kp_e}r_e r_e^\top .
\end{align*}
Indeed $L_e$ has eigenvalues $k-1$ and $-1$. The bracket at one is $p_e L_e+(k-1)p_e^2\1\1^\top/(1-kp_e)$ in each block. Also $Vg=0$ and the kernel of $K(1)$ is exactly the span of $g$. On each block $A_e g$ sums to zero and has squared norm $1/n$. Differentiating the inverse on this eigenspace gives
$g^\top K'(1)g=-\sum_e p_e(1-p_e)/n$.
By the cofactor formula at a simple zero eigenvalue,
\begin{equation}\label{loopid}
 -\mathcal D'(1)=(1-S_2/n)
 \prod_e\frac{1-kp_e}{(1-p_e)^k}\ \Dt(M+V).
\end{equation}

Since $V\succeq0$, $\norm V_{\op}=O(1/n)$ by row sums and $\tr V=k(k-1)S_2+O(1/n)$, the log determinant changes by $\tr V+O(1/n)$ as in Lemma~\ref{remove}. The log product contributes $-k(k-1)S_2/2+O(1/n)$. Thus
\[
 \log[-\mathcal D'(1)]=\log\Gamma+\tfrac12\tr J^2+O(n^{-1}).
\]
For plain permutations ($k=2$, $p=1/n$) the right-hand side is $\log 2+1+O(n^{-1})$. Denote their determinant by $\mathcal D_{\rm perm}$. Comparing with \eqref{Hb}, the proposed theorem would imply
\begin{equation}\label{heur}
 Q_n=(1+o(1))\exp H_{\rm B}(p,s)\sqrt{2\pi n/\mathrm e}
 \sqrt{\frac{\mathcal D'_{\rm perm}(1)}{\mathcal D'(1)}} .
\end{equation}
Both derivatives are negative for large $n$. Formula \eqref{heur} is the precise bridge to a permutation-normalised loop calculation. All operations before invoking \eqref{main} concern the predictors alone. They give no separate evidence of the size of $Q_n$.
\clearpage
\section{An explicit evaluation rule}\label{eval}
The implicit balance in \eqref{main} can be replaced by a prescribed number of operations. This is a fixed-$k$ version of the procedure in the earlier queens note \cite{project}. It does not enter the counting proof.

Start at $z_i=-\tfrac12\log n$ on the axes and $z_\ell=0$ on extras. Perform $t_n=\lceil n\log(n+1)\rceil$ simultaneous updates, computing $v=u+s$ from the current products and taking logarithms entrywise,
\[
 z\ \longleftarrow\ (I-gg^\top)(z-k^{-1}\log v).
\]
Evaluate \eqref{main} at the final weights, including the actual Hessian with diagonal $v$, and call the result $F_n^*$. Then $F_n^*/F_n\to1$.

\begin{proof}
Projection preserves $\Psi$. The AM--GM inequality gives $p'_e\le (p_e/k)\sum_{i\in e}1/v_i$ and $s'_\ell\le s_\ell(k-1+1/v_\ell)/k$. Substitution gives
\[
 \Psi(z')-\Psi(z)\le-k^{-1}\sum_i(v_i-1-\log v_i).
\]
The starting excess is $O(n)$ by Lemma~\ref{start}. Somewhere in the first half of the iterations the sum on the right, before multiplication by $-1/k$, is $O(1/\log n)$. The summands are nonnegative, bounded below away from zero outside any fixed neighbourhood of one, and locally comparable to $(v_i-1)^2$. Hence $\norm{\nabla\Psi}_2=O(1/\sqrt{\log n})$ there.

On $g^\perp$ let $z^*$ denote the optimum. In a fixed small ball about it the Hessian retains a uniform gap by comparison of the positive weights. Integrating the directional second derivative along the ray out from $z^*$, using convexity beyond the ball, gives $\norm{\nabla\Psi(z)}_2\ge c'\min(\norm{z-z^*}_2,1)$. The small gradient therefore forces entry into any fixed sufficiently small ball for large $n$. The derivative at $z^*$ on $g^\perp$ is $I-M/k$. Its norm is uniformly below one, since the nonzero eigenvalues of $M$ are bounded below and its absolute row sums are at most $k$. Within Euclidean distance $r$ the derivative changes by $O(r)$ in operator norm by the row and column sums and $v_i=1+O(r)$. Thus a small ball gives uniform contraction for at least half the updates.

The final maximum displacement is $\eta=O(\exp(-c''t_n))$. The shifted Hessian lies between $\exp(\pm k\eta)$ times its optimum value in quadratic form order. With $q=2n+|\LL|=O(n^2)$, the log determinant and $\sum z_i$ change by $O(q\eta)$, while $S_2$ changes by $O(\eta)$. This proves the ratio claim.
\end{proof}
Each update scans $n^2$ cells. One dense determinant gives a total of $O(n^3\log n+q^3)$ real operations and $O(n^2+q^2)$ memory, counting elementary functions at unit cost and assuming labels already indexed. For ordinary queens $q=6n-2$. This gives an explicit asymptotic evaluation, without a finite-$n$ guarantee of correct rounding or a bit-complexity bound. For finite boards the next page gives a stopping test.

\paragraph{Reproducible checks accompanying the draft.}
The file \texttt{exact.py} verifies the scalar cancellations symbolically and \eqref{loopid} in five finite examples with rational arithmetic, computing the left side directly from the incidence matrix. The file \texttt{history.py} enumerates prefix sets for three small boards under both the full and a conditioned solution law. It checks availability and marker probabilities exactly and evaluates \eqref{chain} using floating-point logarithms. These tests are separate from the counts and local diagnostics of Section~\ref{examples}. None substitutes for proving uniform estimates.
\clearpage
\subsection*{How accurately did we evaluate the predictor?}
The prescribed iteration count is an asymptotic rule. For example, on the ordinary board at $n=30$ it returns only about $75.45\%$ of the balanced prediction. To distinguish numerical error from counting error, write $\widetilde F$ for \eqref{main} evaluated at any positive trial weights on the full board, using the actual Hessian. Project the logs onto $g^\perp$, which changes neither the products nor their predictor. Use trial values below and put
\[
 A=n\min_e p_e,\quad B=\min_{\ell\in\LL}s_\ell,\quad U_0=\max_{\ell\in\LL}u_\ell,\quad
 \lambda=\min\left\{\frac{A}{2},\frac{AB}{A+2dU_0}\right\}.
\]
\noindent\textbf{Residual bound.}
For $v=(x,y,h)\perp g$ the two axis sums are equal. Write $E=\sum_e p_e(r_e^\top v)^2$. Subtracting the extra coordinates in each cell and using Cauchy--Schwarz gives
\[
 A(\|x\|_2^2+\|y\|_2^2)\le\sum_{ij}p_{ij}(x_i+y_j)^2
 \le 2E+2dU_0\|h\|_2^2 .
\]
Since $v^\top Mv\ge E+B\|h\|_2^2$, we have $M\ge\lambda I$ on $g^\perp$. Take $R\ge2\|u+s-\1\|_2/\lambda$ with $2kR<1$. Throughout the radius-$R$ ball the Hessian is between $e^{-kR}M$ and $e^{kR}M$ by comparison of each weight. If $R>0$, integrating along radii shows that the outward derivative on the sphere is at least $\lambda R(e^{-kR}-1/2)>0$. The optimum is inside. For $R=0$ we already have balance. Bounding the log sum by Cauchy--Schwarz, the determinant on $q-1$ directions by quadratic form order, and $S_2$ term by term gives
\[
 \left|\log\frac{\widetilde F}{F_n}\right|
 \le \sqrt q R+\frac{(q-1)kR}{2}+\frac{d(d+1)}{4} S_2\big(e^{2kR}-1\big).
\]
\noindent\textbf{Ordinary queens.}
Here $F_{\rm ref}$ uses further iterations until $\|u+s-\1\|_\infty<4\cdot10^{-15}$. The table uses double precision and published counts \cite{oeis} as input.
\begin{center}\small
\begin{tabular}{rrrrrr}
\toprule
$n$ & $t_n$ & max.\ residual at $t_n$ & $F_n^*/F_{\rm ref}$ & $Q_n/F_n^*$ & $Q_n/F_{\rm ref}$\\
\midrule
8&18&0.117784&0.103206&17.533506&1.809557\\
16&46&0.031774&0.270471&3.835972&1.037520\\
24&78&0.009270&0.558447&1.817294&1.014863\\
30&104&0.003583&0.754496&1.338795&1.010115\\
\bottomrule
\end{tabular}
\end{center}
\noindent A separate rational check at $n=30$ starts from 178 trial weights with denominator $10^{16}$. The log error bound above is below $1.14\cdot10^{-9}$. For an axis principal minor $M_{\hat1}$ deleting one index, $\Gamma=2n\det M_{\hat1}$ by the unit null vector $g$. Thus for $N=337398182595093939472$,
\[
 (N/\widetilde F)^2=\left(\frac{Nn^n\prod_i b_i}{n!}\right)^2 n\det M_{\hat1}\exp(4n+3 S_2).
\]
The companion \texttt{certificate.py} encloses the pivots and exponential with outward rounding. Including the log error gives $1.0101149504\le N/F_{30}\le1.0101149528$. This checks evaluation conditional on the input count. It neither recounts the solutions nor bounds the asymptotic error at other sizes.
\clearpage
\section{How large can the local errors be?}\label{sharp}
Sections~\ref{sharp} and \ref{bounds} give checks and scope limits. The proof of the proposed theorem ends in Section~\ref{thin}. Here a residual $r_j$ denotes the left side minus the explicit right side of equation $j$, omitting its error term.

\subsection{An explicit bound for the determinant remainder}\label{finitebound}
Retain the notation of \eqref{minor}--\eqref{detexp}. Denote by $\|\cdot\|_{\max}$ the maximum absolute entry. Write
\[
\begin{gathered}
 a=m\max_i\sum_j|A_{ij}|,\quad b=\sum_{ij}|A_{ij}|,\quad c_A=m\tr A^2,\quad
 \beta=\|Q\|_{\op},\quad \theta=\|H_{ee}^{-1}\|_{\op},\\
 \chi=m\|H-I\|_{\max},\quad \chi'=m\|Q-I\|_{\max},\quad t=\|Q-I\|_{\fr}.
\end{gathered}
\]
For $m\ge2$ and $\max(k\chi,\beta a)\le m/2$, a balanced child with positive shifted Hessian satisfies
\begin{equation}\label{bound11}
 m^2|r_{11}|\le k^2\chi^2+1+k\theta\chi^2 b+
       \chi'ab+t^2a^2/2+2\beta^3a c_A/3 .
\end{equation}
Indeed, for $|u|\le1/2$ the error after the linear term in $\log(1+u)$ is at most $u^2$, and after the quadratic term it is at most $2|u|^3/3$. For the minor use $\|H_{ee}-I\|_{\fr}\le k\chi/m$, then bound the normalisation error at $-1/m$. Each entry of $H_{Re}H_{ee}^{-1}H_{eR}$ is at most $k\theta\chi^2/m^2$ in absolute value, giving the third term. The next two follow from $\sum_{ij}|(A^2)_{ij}|\le ab/m$ and $\|(Q-I)A\|_{\fr}\le ta/m$. For $Q^{1/2}AQ^{1/2}$ the operator norm is at most $\beta a/m$ and the squared Frobenius norm is at most $\beta^2 c_A/m$. These give the last term.

\paragraph{Uniformity through a possible exit.}
Write $P=m\max p_e$ and $M+E\succeq\delta I$ in the parent, with $0<\delta\le1$. The trial shifted child Hessian is bounded below by $\delta I/2$ when $m\ge 2k(k-1)P/\delta$. The gradient at the restricted old weights has supremum at most $kP/m$. Lemma~\ref{inverse} on this trial matrix gives a uniform inverse bound $C_*$ in supremum norm. The contraction radius is $R_*=2C_*kP/m$ and the derivative on that ball is bounded by $C_*k(\exp(kR_*)-1)$, since the trial Hessian row sums are at most $k$. For large $m$ this bounds the relative change of surviving products by $D_*/m$, where $D_*=4C_*k^2P$. Thus
\[
 a\le k(k-2)P+(k-1)D_*,\quad b\le k(k-1)(k-2+D_*),\quad
 c_A\le k(k-1)P(k-2+D_*^2/m).
\]
Here the lost mass is at most $k$, and the other terms use the surviving mass and \eqref{A2}. Also $\beta\le1/\delta$, $\theta\le k$ and $t\le\beta\|J+E\|_{\fr}$. The entry bounds for $\chi,\chi'$ follow from Section~\ref{loc}. No regularity of the rebalanced child is assumed in these estimates.

\clearpage
\subsection{Sharp error orders for the normaliser and determinant}\label{privtest}
For $m\ge2$ give each cell on a full board $d$ private labels, distinct across all cells. Then $N(S)=m!$, even though $dm^2$ extra labels are active. Put $x=1/m$, $a=1-x$ and $b=1+(d-1)x$. The balance has $p_e=x$, $s_\ell=a$, $b_{\rm axis}=(x/a^d)^{1/2}$ and $S_2=1$.

The extra block per cell is $aI_d+x\1\1^\top$, of determinant $a^{d-1}b$. Let $P$ denote the axis matrix with diagonal blocks $I$ and off-diagonal blocks $x\1\1^\top$. Each private block couples to the axes by $x r\1^\top$ with $r$ the two-axis incidence. Eliminating the extra blocks scales $P$ by $1-dx/b=a/b$ because $\sum_e x r r^\top=P$. The shift direction is unaffected. Thus
\begin{equation}\label{privateexact}
 \Gamma=2(a^{d-1}b)^{m^2}(a/b)^{2m-1},\qquad
 \log(T/m!)=-dm-dm(m-1)\log a .
\end{equation}
For $m\ge3$, each child has the same construction at size $m-1$, apart from isolated extras of weight one. Thus $Z=[F_{m-1}/(m-1)!]/[F_m/m!]$. Expanding \eqref{privateexact} gives
\[
 \log(F_m/m!)=-\frac{d^3}{6m}
 +\frac{d(d-1)(3d^2-d-1)}{24m^2}+O_d(m^{-3}),\qquad
 \log Z=-\frac{d^3}{6m^2}+O_d(m^{-3}).
\]

\paragraph{Checking the two determinant errors.}
The pseudoinverse $P^+$ vanishes on $g$, is $1/2$ on the constant unit direction and the identity on the remaining subspace. Thus $r^\top P^+r=2-x$. The private diagonal of $H-I$ is
\[
 \underbrace{1/a-x/(ab)-1}_{\text{inverse private block minus identity}}
       +\underbrace{x^2(2-x)/(ab)}_{\text{Schur term}}
 =\frac{(d+1-x)x^2}{ab}.
\]
It follows from block inversion and $\tr P^+=2m-3/2$ that
\[
 Y=d(d+1-x)/b,\qquad X=Y/a+(b/a)(2m-3/2)-2m+2,\qquad B_2=2+dx .
\]
For a cell surviving the deletion the relative product change is $x/a$. Multiplying by the mass $(m-1)^2/m$ of disjoint choices gives $1-x$. Thus $\av{A_{ij}}=J_{ij}(u_i+u_j-1-x)$ for $i\ne j$. By \eqref{A2}, $\av{\tr A^2}=4\lambda(1-x)+k(k-1)x$. The weighted sum of the explicit right side of \eqref{detexp} is therefore $Y+xX-2\lambda(1-x)-k(k-1)x/2$.

Let $G(x)=\log(\Gamma/2)$ from \eqref{privateexact}. For fixed $d$ its apparent poles at zero are removable by the log series. The exact weighted change is $[G(x/(1-x))-G(x)]/x$. Subtract the preceding expressions, dividing by $m$ for the individual error in \eqref{detexp} by symmetry. Taylor expansion yields
\begin{equation}\label{sharpres}
 r_{11}=\frac{8d^3-9d^2-17d+3}{6m^2}+O_d(m^{-3}),\qquad
 r_{12}=\frac{d(11d^2+3d-2)}{6m}+O_d(m^{-2}).
\end{equation}
For $d=2$ the respective coefficients are $-1/2$ and $16$. The orders in the first estimate of \eqref{Z}, in \eqref{detexp} and in \eqref{meanG} are therefore attained. By symmetry the transition probabilities in the second estimate of \eqref{Z} are exact here.
\clearpage
\section{Limits of transfer}\label{bounds}
Each example below removes a specific safeguard of the proposed theorem. None is a counterexample under its stated assumptions.

\subsection{Positive slack at each size can be insufficient}
Let $n$ be odd and $1\le r<n$. On the first $n-r$ rows take two distinct families $i+j$ and $i-j$ modulo $n$. On the last $r$ rows give each cell two private labels. Linearity holds since $2$ is invertible modulo $n$. Put $\alpha=r/n$ and $\beta=1-1/n$. At balance $p_e=1/n$, with slack $\alpha$ on modular labels and $\beta$ on private labels. Indeed take $1/\sqrt n$ on the columns and $1/(\sqrt n\,s^2)$ on each row whose cells have common slack $s$. All slacks are positive, and the shifted Hessian is positive definite by full support. Thus $F_n>0$.

\paragraph{One free row.}
Take $r=1$. Both modular families would have to use $n-1$ distinct residues on the restricted rows. For any permutation $\pi$, each sum $\sum_i(i\pm\pi(i))$ is zero modulo $n$ since $n$ is odd. A complete residue system also sums to zero. The free row must therefore supply precisely the missing residue in each projection. Both full projections would be permutations modulo $n$.

Writing $S=\sum_{i=0}^{n-1} i^2$, the sum of $(i+\pi(i))^2+(i-\pi(i))^2$ would give $2S\equiv4S\pmod n$, so $n\mid 2S$. But $6S/n=(n-1)(2n-1)\equiv1\pmod3$ when $3\mid n$. Hence $Q_n=0<F_n$ for every $n=6h+3$, $h\ge0$. This reduces the example to the toroidal obstruction attributed to P\'olya (see \cite[p.~v]{bk}).

\paragraph{Why the uniform assumption matters.}
For \emph{every} doubly stochastic witness, the sum of the loads of one modular family is $n-r$. Mean slack is $r/n$, so no alternative witness can give uniform slack for $r=1$. The spectral gap also degenerates. Take the vector equal to $-2$ on restricted rows, one on both modular families and zero elsewhere. Its sum on every cell is zero. After projection onto $g^\perp$ its squared norm is $2n(2-\alpha^2)$ and its energy is $2r$. The Rayleigh quotient $\alpha/(2-\alpha^2)$ tends to zero when $r=1$.

\paragraph{A comparison with fixed slack.}
For $r=n/3$, $W_e=1/n$ now works with $c=1/3$. The code \texttt{wrap.cpp} assigns columns to restricted rows, then multiplies by $r!$. The separate computation \texttt{predict.py} uses \eqref{bal} and \eqref{main}. Selected finite results follow.
\begin{center}\small
\begin{tabular}{@{}rrrrr@{}}
\toprule
$n$ & $r$ & Exact $Q_n$ & Approximate $F_n$ & $Q_n/F_n$\\
\midrule
9 & 1 & 0 & 9.0283 & 0\\
15 & 1 & 0 & 822.79 & 0\\
9 & 3 & 3\,240 & 2\,527.32 & 1.281992\\
15 & 5 & 255\,614\,400 & 249\,698\,075 & 1.023694\\
21 & 7 & 268\,271\,271\,444\,960 & $2.66638\cdot10^{14}$ & 1.006127\\
\bottomrule
\end{tabular}
\end{center}

\clearpage
\subsection{A growing number of labels}
Return to the private labels of Section~\ref{privtest}, with $m=n$. Allow $1\le d\le n^{1/3}$ to vary. Here all $n!$ permutations are legal, and the uniform witness gives slack $1-1/n$. It would be invalid to use an $O_d$ error with a varying parameter. Instead use the exact formulas \eqref{privateexact}. For $|z|<1$,
\[
 \left|\log(1+z)-\sum_{j=1}^h\frac{(-1)^{j+1}z^j}{j}\right|
 \le\frac{|z|^{h+1}}{(h+1)(1-|z|)} .
\]
Apply this with $z=-1/n$ and $z=(d-1)/n$, retaining degree three in terms multiplied by $n^2$, and degree two in terms multiplied by $O(n)$ in the determinant. Expand the log in $T$ to degree three. The combined remainder is $O((d+1)^4/n^2)$ with an absolute constant. Consequently
\[
 \log(F_n/n!)=-\frac{d^3}{6n}+O((d+1)^4/n^2).
\]
For $d=\lfloor n^{1/3}\rfloor$ this gives $F_n/Q_n\to\mathrm e^{-1/6}$. The formula cannot hold in unrestricted growing rank, even with no effective extra exclusions. This example does not identify a general threshold for growing $d$.

\subsection{Repeated constraints}
For even $n\ge4$, duplicate the parity colour $(i\bmod 2,(i+j)\bmod n)$ of Section~9.2 (board A in Section~\ref{twins} when $4\mid n$) with a second name but exactly the same incidences. The solution sets agree. Both models have $p_e=1/n$ and slack $1/2$, yet cells of a common colour now share two labels. This violates linearity.

The original determinant is $\Gamma_1=1/4$. For two copies, each colour contributes a block with diagonal one and off-diagonal $1/2$. These $2n$ blocks give determinant $(3/4)^{2n}$. The inverse of each block contracts the vector $(1,1)$ against itself to give $4/3$. The Schur correction on the axes is thus multiplied by $4/3$. In the notation of Section~\ref{twins} the constant modes now contribute a nonzero eigenvalue $2/3$, the two parity contrasts each give $1/3$, and all remaining shifted eigenvalues are one. Hence
\[
 \Gamma_2=\frac{2}{27}(3/4)^{2n},\qquad
 \frac{F_n^{(2)}}{F_n^{(1)}}=\sqrt{\frac{27}{8}}\,\mathrm e^{-1}
                  \left(\frac{8}{3\mathrm e}\right)^n\longrightarrow0 .
\]
We used $T_n^{(h)}=n!(2/\mathrm e)^{hn}$ for $h=1,2$ and $S_2=1$. Both predictors cannot be asymptotic to the same count. This contradiction to universal validity without linearity is independent of the proposed theorem. The duplicate also destroys the one-cell-per-entry property used in \eqref{A2}.

\boxnote{\textbf{Applying the formula elsewhere.} First check the actual intersections of constraints, including the two compulsory axes. Remove duplicate labels and check the number of labels per cell. Then exhibit one uniformly comparable doubly stochastic witness with uniformly positive extra slack. The local calculation allows holes under its own hypotheses. The global proof starts from a full board.}
\clearpage
\section{How far can the determinant vary?}\label{half}
Consider every proper colouring of $K_{n,n}$ in which each colour occurs exactly $n/2$ times, for even $n\ge2$. There are $2n$ colours. Proper means that a colour occurs at most once in any row or column. The uniform witness has slack $1/2$. By Section~9.2, all these boards have the same factors in $F_n$ except for $\Gamma$. We can determine the extremal range of that remaining factor independently of the counting argument.

\begin{prop}[Finite determinant bounds]\label{range}
For every such colouring, with $h=2n-2$,
\[
 \frac14\ \le\ \Gamma\ \le\ (1-1/h)^h.
\]
The lower endpoint is attained for every even $n$. Some colouring at each such $n$ has $\Gamma\ge\exp\{-1-(3n-4)/(2n(n-1))\}$. In particular the maximum tends to $\mathrm e^{-1}$.
\end{prop}
\begin{proof}
Let $B$ be the $2n$ by $2n$ matrix of axis--colour incidences divided by $n$. Every row and column of $B$ sums to one. With $w=\1/\sqrt{2n}$ on the axes put $V=BB^\top-ww^\top$. Eliminating the identity colour block from the shifted Hessian gives
\[
 \Gamma=\det\left[
 \begin{pmatrix} I & \1\1^\top/n\\ \1\1^\top/n & I\end{pmatrix}
       +gg^\top-BB^\top\right]=\det(I-V).
\]
Indeed the first two matrices together equal $I+ww^\top$. We have $V\succeq0$ since $V=B(I-ww^\top)B^\top$. It kills both $w$ and $g$ and has trace $2-1=1$. For $v=(x,y)\perp w,g$ both axis sums vanish. Cauchy--Schwarz within each colour $a$ gives
\[
 v^\top Vv=\frac{1}{n^2}\sum_a\left(\sum_{(i,j)\in a}(x_i+y_j)\right)^2
 \le\frac{1}{2n}\sum_{i,j}(x_i+y_j)^2=\frac12\|v\|_2^2.
\]
Thus the $h$ eigenvalues on this subspace lie in $[0,1/2]$ and sum to one. The chord bound $\log(1-t)\ge-2t\log 2$ gives the lower bound. AM--GM gives the upper bound. The parity colouring of Section~9.2 attains the lower bound.

\paragraph{Spreading the spectrum.}
Split each cyclic sum $r=i+j\bmod n$ into two colours using a uniformly random balanced sign vector $\sigma_r$ on its rows, independently across $r$. Write $(P_r x)_j=x_{r-j}$ with indices modulo $n$ and $v_r=(\sigma_r,P_r\sigma_r)$. The two columns of $B$ for $r$ are $(\1\pm v_r)/(2n)$. Consequently
\[
 V=\frac1{2n^2}\sum_r v_rv_r^\top,\qquad
 \E\tr(V^2)=\frac{1}{4n^4}\sum_{r,s}\E(v_r^\top v_s)^2 .
\]
For $r=s$ the summand equals $4n^2$. For $r\ne s$, $P_r^\top P_s$ is a nonidentity cyclic shift $D$. With $\Pi=I-\1\1^\top/n$, the covariance of a balanced sign vector is $n\Pi/(n-1)$ by symmetry and its zero sum. Independence therefore gives
\[
 \E(v_r^\top v_s)^2
 =\left(\frac{n}{n-1}\right)^2\|\Pi(I+D)\Pi\|_{\fr}^2
 =\left(\frac{n}{n-1}\right)^2(2n-4).
\]
\clearpage
The last equality uses $\tr D=0$ and removes the squared contribution $4$ of the constant direction. Summing the diagonal and off-diagonal terms gives
\[
 \E\tr(V^2)=\frac1n+\frac{n-2}{2n(n-1)}=\frac{3n-4}{2n(n-1)}.
\]
At least one split has $\tr(V^2)$ at most this mean. Since $0\le-\log(1-t)-t\le t^2$ on $[0,1/2]$ by the log series, that split gives the claimed lower bound on the maximum.
\end{proof}

\subsection*{A conditional extremal prediction}
Write $Q_{\min}(n), Q_{\max}(n)$ for the least and greatest numbers of rainbow permutations over the entire class above, and $a_n=n!(2/\mathrm e)^n$. The balanced predictor simplifies exactly to $F_n/a_n=\sqrt{2/(\mathrm e\Gamma)}$. Thus, \textbf{if \eqref{main} holds}, then along the even integers
\[
 \frac{Q_{\min}(n)}{a_n}\longrightarrow\sqrt{2},\qquad
 \frac{Q_{\max}(n)}{a_n}\longrightarrow\sqrt{8/\mathrm e},\qquad
 \frac{Q_{\max}(n)}{Q_{\min}(n)}\longrightarrow 2/\sqrt{\mathrm e}.
\]
Indeed the determinant bounds constrain the predictors on sequences of minimisers and maximisers of the true count. The low-determinant parity sequence and the high-determinant splits just constructed give the opposite bounds. All four sequences have common feasibility constants. No interchange of a pointwise limit with an unrestricted extremum is needed.

\subsection*{Equal predictors can give different finite counts}
For $n=4$ the following two arrays give the same determinant $9/32$ and the same $F_4$. Each letter denotes one colour within its own board.
\[
 \begin{array}{c@{\qquad\qquad}c}
 \begin{pmatrix}
 a&b&c&d\\ b&a&d&c\\ e&f&g&h\\ g&h&e&f
 \end{pmatrix}
 &
 \begin{pmatrix}
 a&b&c&d\\ b&a&e&c\\ d&f&g&h\\ f&e&h&g
 \end{pmatrix}\\[6pt]
 Q=8 & Q=14
 \end{array}
\]
To count, exclude permutations using both cells of any colour. Each pair excludes two permutations. Two such exclusions overlap once exactly when their pairs together use four rows and four columns. Three exclusions cannot overlap. Hence $Q=24-8\cdot2+b=8+b$, where $b$ counts complementary pairs of colours. Here $b$ is zero and six respectively.

The companion \texttt{half\_size.py} fixes the least unpaired cell and tries every mate off its row and column. This visits each partition once up to colour names. It checks all $41\,409$ partitions, comparing the count with inclusion--exclusion, and evaluates the shifted and reduced determinants using integer elimination. It finds 35 determinant values, with counts $8$, $12$ and $14$ at $9/32$. These are finite statements. They rule out recovery of the exact count from the predictor at every size and leave the proposed limit open.

\paragraph{Why Lemma~\ref{lists} limits occurrences.}
In the parity colouring with $n\equiv2\bmod 4$ the identity permutation is legal. Equal sums $2i\bmod n$ for distinct rows force a difference $n/2$, which changes parity. Fix one colour $\ell$ and take $n$ copies of its vacancy indicator in the list, each with coefficient one. Then $Y=\1_{V_\ell}$ and $Y_0=1/2$, so $|Y-Y_0|=1/2$ on every solution. Thus a bound on term size and list length alone cannot give the concentration used in Section~\ref{thin}.
\clearpage
\section*{Ordinary queens and the formal target}
\noindent\textbf{What an explicit answer would mean.}
Green's Problem 97 asks for the asymptotic number of arrangements on the ordinary board \cite{green}. In the formal statement \cite{fc}, $Q_n$ counts permutations $\sigma$ of $\{0,\ldots,n-1\}$ with both $\sigma(i)-i$ and $\sigma(i)+i$ injective over the integers. There is one square in each row and column. Changing the sign of a difference preserves equality of labels. The proposed answer to this particular problem is
\[
 S_0=1,\qquad
 S_n=\frac{n!}{n^n}
 \exp\!\left(-2n-\sum_i \widehat z_i-\tfrac32\sum_e(\widehat p_e)^2\right)
 \sqrt{\frac{2}{\det(\widehat M+gg^\top)}}\quad(n\ge1).
\]
Here hats denote the \emph{last iterate} in Section~\ref{eval} with $k=4$, including its actual diagonal. The positive products and diagonal slacks give a positive shifted Hessian by the sum-of-squares test. There are $6n-2$ labels. This recipe uses the board alone and takes $O(n^3\log n)$ real operations at unit cost for elementary functions. The target is $Q_n\sim S_n$. At finite sizes there is no rounding guarantee. Even at $n=30$ the prescribed iterate gives $Q_n/S_n\simeq1.339$, whereas solving the balance more closely gives $Q_n/F_n\simeq1.010$.

\paragraph{Which parts of the general argument survive?}
The geometry in Section~9.1 supplies the witness and linearity. For distinct rows $i,r$, the equality $\sigma(r)-i=\sigma(i)-r$ would imply $\sigma(i)+i=\sigma(r)+r$. The sum case similarly gives a repeated difference. This excludes the two-owner obstruction and removes Lemma~\ref{two}. The three- and four-owner estimates, entropy for conditioned families, the four-label cancellation, regularity under both laws, the terminal permanent estimate and the accuracy of the iteration are still needed.

\paragraph{A finite implication checked in Lean.}
At one size let $F=F_n>0$, $S=S_n$, $a=\Prb_A(\good)$, $u=\Prb_U(\good)$ and $W=W_{\good}$. Suppose $0\le a\le1$, $W=Q_n u$ and Section~\ref{paths} gives
\[
 (1-\eps)(1-b)aF\le W\le(1+\eps)\mathrm e^b aF .
\]
Let $0\le t\le1$ bound $\eps,b,\mathrm e^b-1,|1-a|,|1-u|$ and $|S-F|/F$, with $\eps,b\ge0$. The two factors multiplying $aF$ lie between $1-2t$ and $1+3t$. Thus $|W-aF|\le3tF$. Set $h=3t$. Then $|(Q_n-F)u|\le3hF$. If $6t\le1$, both $u\ge1/2$ and $S\ge F/2$ hold. Consequently
\[
 |Q_n-S|\le7hF\le42t\,|S|.
\]
The modules \texttt{G2.Envelope} and \texttt{G2.Limit} derive this bound and its relative limit for $t\to0$, taking the product upper bound as a scalar. The application must supply the inequalities, including both probability estimates. The module \texttt{G2.Ordinary} checks the geometry. The formal work stops short of the count and its asymptotic.

\paragraph{An exact sieve answers a different computational question.}
The Lean proof in \cite{kent} uses three subset sums over columns and two diagonal families. It establishes equality at every size and invokes eventual equality. Compare Pratt's diagonal sieve \cite{pratt}. Exact evaluation by expanding up to $2^{5n}$ summands gives no growth estimate by itself. Our proposed estimate uses neither sieve as a premise.

\paragraph{Other relative estimates.}
RiverMint78 \cite{riv} also uses balanced weights. The displayed estimator combines a Ryser sum with quadrature for an interpolation in diagonal occupancies. In \cite{asi}, asieke propagates three masks by row and rounds intermediate counts. Here the proposed reduction compares the change in a determinant across deletions. We have not compared all error terms or established priority.
\clearpage
\section{Status, checks and contributions}\label{status}
\noindent\textbf{What is proposed.}
The main claim is \eqref{main} for fixed $d$ under both hypotheses of Section~1. The proof uses \cite[Proposition 3.1]{dw} after the reductions in Section~\ref{private}. AI-assisted checks covered the uniformity argument in that source and the substitution here. The weaker log estimate in Section~\ref{entropy} and Proposition~\ref{range} are independent of this input. The public proposals \cite{riv,asi} were comparison material. We claim no equivalence or priority.

\par\noindent\textbf{What was tested.}
The companion checks reproduce the twelve outputs of \cite{previous} and the four added in G2.1. The script \texttt{ordered.py} enumerates all orders for seven conditioned families, verifying \eqref{chain} by rational products. In 171 object--stage--family cases availability has strictly larger support than the next-object law. The file \texttt{thinning.py} checks 70,944 conditional label expectations and 14,364 row-pair bounds with exact arithmetic. The file \texttt{endpoint.py} checks counts and both determinant normalisations on 17 supports. These finite checks cannot establish uniform error bounds.

\par\noindent\textbf{Which statements Lean checks.}
The integer feasibility witness in Section~9.1 and the implication from the block gap to the centred contraction in Section~\ref{private} are checked. Finite forms of \eqref{chain}, the entropy upper bound, cost absorption and Lemma~\ref{lists} are conditional. The formal hypotheses include compatible prefix laws, owner exposures, the average logarithm estimate and, for the cost bound, a counting lower bound. Constructing these data uniformly for every conditioned family, proving both typicality estimates, and connecting the matrix and permanent arguments to the count remain open formal tasks. A separate earlier project checks conditional transfer and parts of a four-label calculation.
\par\noindent\textbf{Reproducibility.}
The \href{https://github.com/gabrielareto/green97/tree/877ca73498198ac30a303079517bd434b87ef5d8/g2.2}{G2.2 tests and Lean sources} are pinned at \texttt{877ca73}. The SHA-256 digest below identifies \texttt{CORE.sha256}.
\par\noindent{\small\texttt{c5a3f0123a223d834deb979d51964b7d4536979cb9d4cc80c0652eda7eb4aa7d}}\par
\subsection*{Contributions, AI use and verification}
\begingroup\small\fontsize{9.8}{11.8}\selectfont
\noindent\textbf{Gabriel Arellano.}
In 2017 Arellano modelled labelled queens as independent draws with replacement, treating coincidences as failures, and asked how much area remained after a legal pair. He documented overlaps of attack regions. In 2020 he implemented tests of $i,j,i+j,i-j$, joint conflicts and unions by concentric frame. One average still included attacking pairs. He later proposed investigating row exchanges to recover a missing probability and prioritised cumulative error on the full ordinary board. He asked for a transferable justification of a heuristic, comparison with other proposals and attempts to break (9)--(12), entropy and survival. For G2.2 he selected the entropy and permanent arguments for audit and requested selective formalisation. He later asked which steps the ordinary-board target actually requires.

\par\noindent\textbf{ChatGPT.}
In the wider queens project ChatGPT identified the conditioning mismatch and developed vacancy weights, determinant corrections, deletion and the two probability laws present in the ordinary-board draft v0.1. In G1 it proposed the fixed-$d$ cancellation, private-label reduction and two-owner bound. AI critiques led to the explicit determinant remainder and the one-way support condition in G2.0. In G2.1 ChatGPT isolated the finite transfer, quantified vacancy concentration, tested the iteration, bounded numerical residuals and derived Proposition~\ref{range}. For G2.2 separate AI runs examined the entropy and permanent arguments and formalised cost absorption. ChatGPT integrated the elementary lower bound, derived the separate log estimate, constructed the closing-gap test, implemented the spectral implication in Lean and aligned the text with the integer witness. For the 29 December revision, AI runs formalised the ordinary-board geometry and the conditional relative error bound, compared the exact sieve with direct counts and mapped the remaining proof obligations. ChatGPT wrote the text and code. These runs share project material.

\par\noindent\textbf{Other work and responsibility.}
Frames and sampling conventions have precedents \cite{chz,landau}. Bill Parker's data and reduction \cite{parker} informed separate coefficient work \cite{trees}. The corresponding checks do not verify \eqref{main}. The record \cite{previous,project} includes dated files and partial conversation summaries. Arellano is project contact. Publication authorship remains undecided. No complete Lean proof, independent human verification or human acceptance of responsibility for the whole argument is recorded.
\endgroup

\end{document}